\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=27mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{deepblue}{RGB}{19,62,104}
\definecolor{deepgreen}{RGB}{0,92,85}
\usepackage[hypertexnames=false,hyperfootnotes=false,colorlinks=true,linkcolor=deepblue,
  citecolor=deepgreen,urlcolor=deepblue]{hyperref}
\hypersetup{pdftitle={An O((log n)\string^(2/3))-Competitive Deterministic Algorithm for Online Matching on the Line},
  pdfauthor={Tsubasa Harada},
  pdfkeywords={online algorithms, metric matching, competitive analysis, local algorithms}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\ALG}{\mathrm{ALG}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\HH}{\mathcal H}
\newcommand{\EE}{\mathcal E}
\newcommand{\CC}{\mathcal C}
\newcommand{\ind}{\mathop{\mathbf{1}}\nolimits}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\IL}{I_{\mathrm L}}
\newcommand{\IR}{I_{\mathrm R}}
\newcommand{\dL}{d_{\mathrm L}}
\newcommand{\dR}{d_{\mathrm R}}
\newcommand{\clamp}{\operatorname{clip}}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert#1\rVert_\infty}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\begin{document}
\begin{center}
{\LARGE\bfseries\boldmath An \(O((\log n)^{2/3})\)-Competitive Deterministic\\[3pt]
Algorithm for Online Matching on the Line\par}
\vspace{12pt}
{\large Tsubasa Harada\par}
\vspace{3pt}
Institute of Science Tokyo\\
\href{mailto:harada.t.30af@m.isct.ac.jp}{\texttt{harada.t.30af@m.isct.ac.jp}}
\end{center}
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\textbf{Human understanding: none.} The proofs and this manuscript were generated with AI. See the methodology statement at the end of the paper.}
\endgroup

\begin{abstract}
In online matching on the line, each of \(n\) requests must be matched immediately and irrevocably to an unused server from a given set of \(n\) servers. The cost is the sum of the distances of the matched pairs.
We give a deterministic \(O((\log n)^{2/3})\)-competitive algorithm, improving the logarithmic upper bound of Raghvendra (SoCG 2018).
When a request lies strictly between two consecutive available server locations, a \emph{local} algorithm chooses one of them using only the relative positions of servers and requests and the assignment history in that interval. A local algorithm is \emph{symmetric} if it chooses opposite sides on any two distinct local inputs that are mirror images of each other.
Antoniadis, Fischer, and T\"onnis (LATIN 2018) proved an \(\Omega(\log n)\) lower bound for deterministic local symmetric algorithms and conjectured that it holds without symmetry. Our algorithm is local and asymmetric, disproving their conjecture. We show that the exponent \(2/3\) is optimal by proving an \(\Omega((\log n)^{2/3})\) lower bound for all deterministic local algorithms, even for equally spaced servers.
\end{abstract}

\section{Introduction}

Place \(n\) servers on the real line. Their positions are known in advance. The \(n\) requests arrive one at a time. Each request must be assigned to an unused server before the next request arrives. Each assignment is irrevocable and costs the distance between the request and the server. We seek to minimize the total cost.

Consider a request strictly between two consecutive available server locations. We use the notions of locality and symmetry from Antoniadis, Fischer, and T\"onnis~\cite[Definitions~1 and~2]{AFT}. A \emph{local} algorithm chooses one of these two locations using only information from the closed interval between them. For fixed \(n\), the local input consists of the initial server positions, the earlier requests and their assignments in order, and the current request. All positions are measured relative to the left endpoint.

To reflect the local input, reflect every position about the midpoint of the interval, including the current request and both endpoints of each earlier assignment. The order of arrivals stays the same. A local algorithm is \emph{symmetric} if it chooses opposite sides on any two distinct local inputs related by this reflection. When the reflection leaves the local input unchanged, either choice is allowed~\cite[discussion following Definition~2]{AFT}.

Antoniadis, Fischer, and T\"onnis~\cite[Theorem~1]{AFT} proved that every deterministic local symmetric algorithm has competitive ratio \(\Omega(\log n)\). They conjectured that the same lower bound holds for all local algorithms~\cite[Section~4]{AFT}.

We disprove this conjecture. Our deterministic local algorithm has competitive ratio \(O((\log n)^{2/3})\), and we prove that the exponent \(2/3\) is optimal under locality alone. The upper bound also improves the \(O(\log n)\) guarantee of Raghvendra~\cite{Rag} for deterministic online matching on the line. Whether access to information outside the interval can further improve the deterministic ratio remains open.

\subsection{Model and main results}

We call each distinct initial server position a \emph{site} and denote the number of sites by \(m\). The capacity of a site is the number of servers initially placed there. A site is \emph{available} as long as at least one of its servers is unused. Requests can occur anywhere on the line and several requests may arrive at the same position. Write \(\ALG_t\) for the cost incurred on the first \(t\) requests and \(\OPT_t\) for the minimum cost of matching these requests to \(t\) distinct servers. We omit the subscript when \(t=n\). A deterministic algorithm is \(R\)-competitive if \(\ALG\le R\OPT\) holds for every input, with no additive term. We take all logarithms to base two.

\begin{definition}[Locality]\label{def:local}
If a server is available at the request location, a local algorithm uses one there. Otherwise it uses the closest available site on one of the two sides, taking the only available side if necessary. When both sides are available, let \(s_{\rm L}<s_{\rm R}\) be these two sites. For a fixed \(n\), the algorithm makes the same choice whenever a translation identifies the initial sites and capacities in \([s_{\rm L},s_{\rm R}]\), the ordered list of earlier requests in the interval together with the positions to which they were assigned, and the current request.
\end{definition}

The history in Definition~\ref{def:local} records the order of requests within the interval and excludes their global arrival times. Our lower bound allows the rule to know \(n\), whereas our algorithm does not use \(n\). Koutsoupias and Nanavati~\cite[Property~1]{KN} use the term \emph{locality} for the requirement that the algorithm choose one of the two surrounding servers. Definition~\ref{def:local} also restricts the information used to make that choice, following Antoniadis, Fischer, and T\"onnis~\cite[Definition~1]{AFT}.

\begin{theorem}[Upper bound]\label{thm:upper}
There is a deterministic local algorithm for online matching on the line with competitive ratio \(O((1+\log m)^{2/3})\). With rational coordinates and explicitly listed servers, the algorithm runs in polynomial time.
\end{theorem}

\begin{theorem}[Lower bound]\label{thm:lower}
For all sufficiently large \(n\), every deterministic local algorithm on the sites \(1,\ldots,n\), with one server at each site, has competitive ratio \(\Omega((\log n)^{2/3})\). The adversary can place all requests at server sites.
\end{theorem}

Thus the optimal competitive ratio for deterministic local algorithms is \(\Theta((\log n)^{2/3})\), even on equally spaced sites with unit capacities. Section~\ref{sec:asymmetry} shows that our algorithm can strictly prefer the left server on both a local input and its distinct reflection. Thus the asymmetry persists regardless of how ties are broken.

\paragraph{General metrics.}
Kalyanasundaram and Pruhs~\cite{KP} and, independently, Khuller, Mitchell, and Vazirani~\cite{KMV} established the optimal deterministic competitive ratio of \(2n-1\) for general metrics.
Against an oblivious adversary, Meyerson, Nanavati, and Poplawski~\cite[Theorem~4.3]{MNP} gave a randomized \(O(\log^3 n)\)-competitive algorithm. Bansal, Buchbinder, Gupta, and Naor~\cite{BBGN} improved the bound to \(O(\log^2 n)\). A recent preprint by Harada~\cite[Theorem~1.1]{Har} gives a further improvement to \(O((\log m/\log\log m)^2)\) as the number \(m\) of sites grows.
Even on the uniform metric, every randomized algorithm has competitive ratio \(\Omega(\log n)\)~\cite[conference version, Section~3.1]{BBGN}.

\paragraph{The line.}
By \thm{thm:upper}, the line admits a deterministic ratio of \(o(\log n)\).
Antoniadis et al.~\cite{ABNPS} obtained the first sublinear deterministic bound via the \(k\)-lost-cows problem. Their algorithm is local and asymmetric, as observed by Antoniadis, Fischer, and T\"onnis~\cite[Section~1.1]{AFT}. The latter authors also proved a logarithmic lower bound for certain asymmetric local rules under a condition on the spacings in their recursive construction~\cite[Theorem~2]{AFT}.
For the Robust Matching algorithm introduced by Raghvendra~\cite{RM}, Nayyar and Raghvendra~\cite[Theorem~1]{NR} obtained an \(O(\log^2 n)\) bound on the line. Raghvendra~\cite{Rag} subsequently showed that its ratio is \(\Theta(\log n)\).

For randomized algorithms on the line, Gupta and Lewi~\cite{GL} obtained \(O(\log n)\) by combining their analysis of Harmonic with a guess-and-double procedure to control the spread of the servers. Peserico and Scquizzato~\cite{PS} proved a lower bound of \(\Omega(\sqrt{\log n})\) for \(n=2^k-1\). Recent preprints by Gor and Roy~\cite[Theorem~1]{GR} and Peng and Wu~\cite[Theorem~1]{PW} each give an \(O(\sqrt{\log n})\)-competitive randomized algorithm. We adapt the level-bit representation of Gor and Roy~\cite[Section~2.1]{GR} and use the gap entropy of Peng and Wu~\cite[Equation~(1)]{PW}.

\subsection{A bound for every prefix}\label{sec:entropy}

Write \(s_1<\cdots<s_m\) for the sites. We call \((s_j,s_{j+1})\) an \emph{elementary interval} and write \(w_j=s_{j+1}-s_j\). For a closed interval \(J\) with two distinct sites as endpoints, let \(\eta(J)\) be the entropy of the distribution that assigns probability \(w_j/|J|\) to each elementary interval \((s_j,s_{j+1})\) in \(J\). The gap entropy \(\HH\) is the maximum of \(\eta(J)\) over all such intervals. Thus
\begin{equation}\label{eq:entropy}
 \eta([s_l,s_r])=\sum_{j=l}^{r-1}\frac{w_j}{s_r-s_l}
                              \log\frac{s_r-s_l}{w_j},
 \qquad \HH=\max_J\eta(J).
\end{equation}
We take an empty maximum of entropies to be zero. Peng and Wu~\cite[Theorem~1]{PW} give the randomized ratio \(\Theta(\sqrt{1+\HH})\) for each placement with at least two sites.

For any interval \(I\), write \(N_t(I)\) for the number of the first \(t\) requests in \(I\) and \(c(I)\) for the number of servers initially in \(I\), counting multiplicities. In the next maximum, \(I\) and \(J\) range over closed intervals with two distinct sites as endpoints. Define
\begin{equation}\label{eq:prefixentropy}
 \HH_t^*=\max\bigl(\{0\}\cup
  \{\eta(J): J\subseteq I,\ N_t(I^\circ)>c(I^\circ)\}\bigr).
\end{equation}
Consider a run of a local algorithm in which the request at time \(t\) lies strictly between consecutive available sites. Take these sites as the endpoints of \(I\). They have been available from the start. By Definition~\ref{def:local}, no request from outside \(I^\circ\) could have used a server in \(I^\circ\). All \(c(I^\circ)\) such servers have already been used, so \(N_t(I^\circ)\ge c(I^\circ)+1\). The subintervals \(J\) in \eqref{eq:prefixentropy} allow us to bound the entropy on the two sides of the request separately in \lem{lem:tail}.

\begin{theorem}[Prefix bound]\label{thm:prefix}
The algorithm of \thm{thm:upper} satisfies, simultaneously for all \(1\le t\le n\),
\[
    \ALG_t\le O\bigl((1+\HH_t^*)^{2/3}\bigr)\OPT_t,
    \qquad \HH_t^*\le \min\{\HH,\log t\}.
\]
\end{theorem}

For any pair \(J\subseteq I\) in \eqref{eq:prefixentropy}, let \(k\) be the number of elementary intervals in \(J\). Each of the \(k-1\) sites in the interior of \(J\) contributes at least one server to \(c(I^\circ)\). Thus
\[
 k\le c(I^\circ)+1\le N_t(I^\circ)\le t .
\]
The entropy of a distribution on \(k\) elements is at most \(\log k\). Hence \(\eta(J)\le\log t\) and \(\eta(J)\le\HH\) by \eqref{eq:entropy}. Likewise, \(\HH\le\log(m-1)\) for \(m\ge2\), with equality for equally spaced sites.

\subsection{Why the exponent is two thirds}

\paragraph{Upper bound.}
For this overview assume that all requests lie in \([s_1,s_m]\). The cut at \(x\) separates \((-\infty,x]\) from \((x,\infty)\). For this cut, let \(h(x)\) be the number of assignments crossing it to the right minus the number crossing it to the left. Each assignment contributes its length to the integral of the number of crossings, counted in both directions. Once all servers have been used, \(h(x)\) equals the number of requests at or to the left of \(x\) minus the number of servers there. Every matching therefore crosses \(x\) at least \(|h(x)|\) times. Matching the requests and servers in sorted order never crosses the same cut in both directions, so \(\OPT=\int |h(x)|\,dx\).

Fix a positive integer \(B\). We seek a potential that starts at zero and increases by at least the cost of each assignment. Its final value must be bounded in terms of \(\int|h|\), which suggests the identity
\[
 |h(x)|=\sum_{j\in\ZZ}\big(\ind\{h(x)\ge j\}-\ind\{0\ge j\}\big)^2 .
\]
We approximate each \(B\ind\{h(x)\ge j\}\) by an integer in \(\{0,\ldots,B\}\). Between consecutive available sites the approximations are required to be nonincreasing in both \(x\) and \(j\). The potential is the minimum, over these approximations, of a fixed multiple of the integrated sum of squared errors minus a nonnegative correction (\sect{sec:potential}). For a request strictly between two consecutive available sites we evaluate the potential for each possible assignment, keeping the available sites fixed for the comparison. We subtract the assignment cost from each value and choose the larger result, breaking ties to the left (\sect{sec:alg}).

To see how the grid size affects the bound, suppose we use the same \(B\) throughout. When all servers have been used, the boundary conditions in \sect{sec:potential} force the approximations to equal \(B\ind\{0\ge j\}\). The integrated squared error is then \(B^2\OPT\). Since we subtract a nonnegative correction, the final potential is \(O(B^2)\OPT\).

It remains to make the potential increase by at least the cost of each assignment. An assignment changes \(h\) by one on the interval it crosses. Take approximations attaining the minimum after the assignment. On the crossed interval, shift their indices by one to compare them with the values \(B\ind\{h(x)\ge j\}\) before the assignment. This preserves the squared errors. The correction uses different formulas for \(j\le0\) and \(j\ge1\), so only one level switches formulas. We use the difference between the two corrections at that level to pay for the assignment (\sect{sec:pay}).

The construction in \sect{sec:arrays} uses \(H\) changes of distance scale, corresponding to successive powers of two. At each step the correction must change by at least a constant near a threshold on the grid. Keeping the threshold fixed would accumulate a change of order \(H\) at one grid point. We move the threshold back and forth by one step per scale. Each grid point is near it on only \(O(1+H/B)\) scales. On all other scales the change is \(O(1/B)\) per scale. This allows us to take \(H\) of order \(B^3\), since then \(1+H/B=O(B^2)\). Section~\ref{sec:arrays} also controls the second differences of the correction in the grid coordinate. With \(H=O(1+\HH)\) we obtain \(B^2=O((1+\HH)^{2/3})\). The algorithm chooses a grid separately for each interval, and \sect{sec:merge} compares the potentials when intervals merge.

\paragraph{Lower bound.}
Antoniadis, Fischer, and T\"onnis~\cite{AFT} combine a block of servers with its reflection. An asymmetric algorithm can choose the same side in both blocks. We instead track the signed crossing counts on selected intervals in each block. We use two representations of these counts, one allowing values in \(\{0,1\}\) and the other in \(\{-1,0\}\). All-zero counts admit both. If the counts in the left block belong to \(\{0,1\}\) and those in the right block to \(\{-1,0\}\), we can force a long assignment by placing a request between the blocks. A leftward assignment subtracts one from the counts in the left block, and a rightward assignment adds one to those in the right block. Thus the combined block admits one of the two representations in either case.

We start with blocks of height zero and pair blocks of equal height to form a block one level higher. The selected intervals in the parent have twice the total length of those in either child. We divide each block's cost by the total selected length in that block. An assignment crossing all selected intervals of one child therefore adds at least \(1/2\) to the average of the two normalized costs. In \sect{sec:lower}, we bound the normalized cost for each representation by a concave function of the fraction of the selected length on which the count takes the larger allowed value.

Both functions are pointwise nondecreasing with height. Let \(D_i\) be the largest increase from height \(i\) to height \(i+1\), maximized over both functions and all fractions. We use \(k=\Theta(\log n)\) steps. We may assume the competitive ratio \(R\) is less than \(k\), since otherwise the lower bound follows immediately. The forced assignments give \(\sum_iD_i=\Omega(k)\). By integrating over slopes we obtain \(\sum_iD_i^{3/2}=O(R^{3/2})\). Jensen's inequality gives
\[
 \sum_{i=0}^{k-1}D_i^{3/2}
 \ \ge\ k\left(\frac1k\sum_{i=0}^{k-1}D_i\right)^{3/2}
 \ =\ \Omega(k).
\]
It follows that \(R=\Omega(k^{2/3})\).

\section{The local algorithm}\label{sec:alg}

If \(m=1\), all assignments have the same cost for a given request, so the algorithm is optimal on every prefix. Suppose \(m\ge2\). Project each request \(x\) onto \([s_1,s_m]\) and denote its projection by \(x'\). For any server position \(s\),
\begin{equation}\label{eq:projection}
 |x-s|=|x-x'|+|x'-s|.
\end{equation}
We run the algorithm on \(x'\) and assign \(x\) to the server it selects. When \(x\) is outside the interval, the rule in \sect{sec:rule} assigns \(x'\) to the nearest available site to \(x\). This assignment is forced by locality. For any prefix, summing \eqref{eq:projection} adds the same total projection distance to the cost of every matching. Until the end of \sect{sec:merge}, we use the projected requests to compute crossing counts.

Cut \([s_1,s_m]\) at all available sites. We call each open interval of positive length in this partition a \emph{gap}. An endpoint of a gap may be unavailable at the boundary of \([s_1,s_m]\). When the last server is used, there is one gap with neither endpoint available. In integrals, we may ignore the finitely many sites and request positions.

\subsection{Parameters of a gap}

For a gap \(I\), we approximate the maximum in \eqref{eq:entropy} restricted to \(J\subseteq\overline I\). Define
\begin{equation}\label{eq:localE}
 E(I)=1+\left\lceil\max_{[s_l,s_r]\subseteq\overline I,\ l<r}
 \ \sum_{j=l}^{r-1}\frac{w_j}{s_r-s_l}
       \left\lceil\log\frac{s_r-s_l}{w_j}\right\rceil\right\rceil .
\end{equation}
Rounding up each logarithm adds less than one to the weighted average because the weights sum to one. The outer ceiling adds less than one more. Hence
\begin{equation}\label{eq:Ebound}
  1+\max_{J\subseteq\overline I}\eta(J)\le E(I)
      \le3+\max_{J\subseteq\overline I}\eta(J),
\end{equation}
where \(J\) has two distinct sites as endpoints. For rational coordinates the inner ceiling lets us compute \(E(I)\) by rational arithmetic and comparisons with powers of two.

For each integer \(v\ge0\) define
\begin{equation}\label{eq:scales}
 K_v=10^5\cdot 4^v,\qquad B_v=4K_v,\qquad H_v=2^{21}\cdot64^v .
\end{equation}
The algorithm uses the index
\begin{equation}\label{eq:index}
 v(I)=\min\{v\ge0:H_v\ge 2\cdot10^6+8192E(I)\}.
\end{equation}
We use the grid \(\{0,\ldots,B_v\}\) and the distance scales \(0,\ldots,H_v\). The moving threshold of \sect{sec:arrays} has period \(B_v\). The constants in \eqref{eq:scales} ensure that
\begin{equation}\label{eq:slack}
  K_v\ge10^5,\qquad H_v\le K_v^3,\qquad 2B_v+4\le H_v/2.
\end{equation}
When \(I\subseteq I'\), every pair of sites considered for \(I\) in \eqref{eq:localE} is also considered for \(I'\). Hence \(E(I)\le E(I')\) and \(v(I)\le v(I')\).

\subsection{The potential at a fixed index}\label{sec:potential}

Fix \(v\) and write \(K=K_v\), \(B=B_v\), \(H=H_v\). For a cut at \(x\), define
\[
 h_t(x)=\#\{\text{requests at or to the left of }x\text{ by time }t\}
       -\#\{\text{servers used there by time }t\}.
\]
Thus \(h_t(x)\) is the signed crossing count. We use \(h\) for the count before an assignment or at a fixed time. Gor and Roy~\cite[Section~2.1]{GR} use the number of unused servers at or to the left of \(x\) minus the number of future requests there. Its change from time \(0\) to time \(t\) is \(h_t(x)\), which we can compute from past assignments. We apply their level-bit representation to this change. For \(j,k,k'\in\ZZ\), write
\begin{equation}\label{eq:bits}
 b_j(k)=\ind\{k\ge j\},\qquad
 \sum_{j\in\ZZ}(b_j(k)-b_j(k'))^2=|k-k'|.
\end{equation}
The summand equals one for \(\min\{k,k'\}<j\le\max\{k,k'\}\) and zero otherwise.

For a gap \(I\), we approximate \(B b_j(h(x))\) by \(p_j(x)\). Let \(\CC_{I,v}\) be the set of arrays \(p=(p_j(x))_{j\in\ZZ,\,x\in I}\) satisfying the following conditions.
\begin{enumerate}
\item Each \(p_j(x)\) is an integer in \([0,B]\). The entries are nonincreasing in \(x\) for each \(j\) and in \(j\) for each \(x\). For all sufficiently large \(|j|\), \(p_j(x)=B b_j(0)\) throughout \(I\).
\item If the left endpoint is unavailable, \(p_j=0\) for \(j\ge1\). If the right endpoint is unavailable, \(p_j=B\) for \(j\le0\).
\end{enumerate}
In particular \(p_j=B b_j(0)\) is always feasible.

For \(s_l<x<s_{l+1}\), set \(w(x)=w_l\). At an interior site use the length of the elementary interval immediately to its left. We measure distances from \(x\) in units of \(\delta_x\), where
\begin{equation}\label{eq:unit}
 e(x)=B\left\lfloor\frac{\log w(x)-4}{B}\right\rfloor,\quad
 \delta_x=2^{e(x)},\qquad
 w(x)2^{-B-4}<\delta_x\le w(x)/16 .
\end{equation}
For real \(a\le b\) write \(\clamp_{[a,b]}(u)=\min\{b,\max\{a,u\}\}\). Define
\[
 \tau_x(d)=\clamp_{[0,H]}(\lceil\log d\rceil-e(x))
 \quad (0<d<\infty),\qquad \tau_x(0)=0,\qquad \tau_x(\infty)=H .
\]
For \(x\in I\), apply \(\tau_x\) to the distances from \(x\) to the left and right endpoints of \(I\) to obtain \(\lambda(x)\) and \(\rho(x)\), respectively. The distance to an unavailable endpoint is taken to be infinite. For a fixed finite \(d>0\) the integers \(\lceil\log d\rceil-e(x)\) differ by multiples of \(B\) as \(x\) varies. We use this congruence before clipping in \sect{sec:tail}.

The correction at \(y=p_j(x)\) uses two nonnegative arrays \(U_i(y),V_i(y)\), defined for integer \(0\le i\le H\), \(0\le y\le B\), with \(U_i(0)=V_i(B)=0\). We give their formulas in \eqref{eq:wave}--\eqref{eq:arrays} and list the bounds used in the analysis in \sect{sec:energy}. Set
\[
 A_{j,x}(y)=
 \begin{cases}
 U_{\lambda(x)}(y)& j\ge1,\\
 V_{\rho(x)}(y)& j\le0,
 \end{cases}
 \qquad d_x(y)=U_{\lambda(x)}(y)-V_{\rho(x)}(y).
\]
Fix \(M=10^{10}\). For any bounded integer-valued step function \(h\) with finitely many jumps, define
\begin{align}
 F_{I,v}(h,p)&=\int_I\sum_{j\in\ZZ}
   \left[M\bigl(p_j(x)-B b_j(h(x))\bigr)^2-A_{j,x}(p_j(x))\right]\,dx,
    \label{eq:F}\\
 P_{I,v}(h)&=\min_{p\in\CC_{I,v}} F_{I,v}(h,p). \label{eq:P}
\end{align}
Only finitely many levels contribute. For sufficiently large \(|j|\), we have \(p_j(x)=B b_j(0)=B b_j(h(x))\), and the correction vanishes by \(U_i(0)=V_i(B)=0\). The potential \(P_{I,v}\) depends on the availability of the endpoints both through \(\CC_{I,v}\) and through \(\lambda,\rho\). Lemma~\ref{lem:attain} proves that the minimum is attained.

\subsection{The decision rule}\label{sec:rule}

If a server is available at the request location, assign the request there. Otherwise, if all available servers lie on one side, use the nearest one. In the remaining case the request lies strictly between two consecutive available sites.

Translate the gap between the sites to \(I=(0,L)\), translating the request, the initial sites, and the history by the same amount. Write \(a\) for the request coordinate and put \(b=L-a\), \(\IL=(0,a)\), and \(\IR=(a,L)\). A leftward assignment decreases \(h\) by one on \(\IL\), and a rightward assignment increases it by one on \(\IR\). Thus the two new counts are given almost everywhere on \(I\) by
\begin{equation}\label{eq:counts}
 h^{\rm L}=h-\ind_{\IL},\qquad h^{\rm R}=h+\ind_{\IR}.
\end{equation}
With \(v=v(I)\), choose the left endpoint if
\begin{equation}\label{eq:rule}
       P_{I,v}(h^{\rm L})-a\ \ge\ P_{I,v}(h^{\rm R})-b ,
\end{equation}
and the right endpoint otherwise. Both terms use the \emph{current} gap and its available endpoints, even if the assignment would exhaust a site. We update availability only after the choice.

To verify Definition~\ref{def:local}, observe that both endpoints have been available from the start. No request outside \(I\) could have been assigned across an interior cut. Projection moves exterior requests only to the extreme sites, which also lie outside the open interval \(I\). The assignments of the requests in \(I\) therefore determine \(h\) on \(I\). All other data in \eqref{eq:rule} depend only on relative positions in \(\overline I\). Servers at the same site may be used in any fixed order.

The ordered request positions in \(I\) and the initial servers in \(\overline I\) suffice to reconstruct these assignments. Replay the requests in \(I\) while keeping the two endpoints available. All earlier choices for requests in \(I\) had their candidates in \(\overline I\), and only requests in \(I\) could have used interior servers. Since the rule uses only the availability of the two endpoints and never their remaining multiplicities, induction gives the original assignments.

\subsection{Basic estimates and implementation}\label{sec:energy}

We use three bounds on \(U,V\), proved in \lem{lem:array}. For either \(A=U\) or \(A=V\),
\begin{align}
 U_i(0)=V_i(B)&=0,\qquad U_i(B)=V_i(0)=256, \label{eq:end}\\
 |A_i(y)-A_i(u)|&\le C(y-u)^2 \quad (u\in\{0,B\}),\label{eq:endbound}\\
 |A_i(y+1)-2A_i(y)+A_i(y-1)|&\le C\quad (1\le y<B),\label{eq:curv}
\end{align}
where \(C=10^6\). Write
\[
   \EE_{I,v}(h,p)=\int_I\sum_j (p_j(x)-B b_j(h(x)))^2\,dx .
\]
By \eqref{eq:end}, \(A_{j,x}(B b_j(h(x)))\) is \(256\) when \(b_j(h(x))\ne b_j(0)\) and zero otherwise. Hence
\[
 \sum_j A_{j,x}(B b_j(h(x)))=256|h(x)|
\]
by \eqref{eq:bits} with \(k=h(x)\) and \(k'=0\). Applying \eqref{eq:endbound} with \(u=B b_j(h(x))\) and \(y=p_j(x)\) gives
\[
 \left|\sum_j\big(A_{j,x}(p_j(x))-A_{j,x}(B b_j(h(x)))\big)\right|
 \le C\sum_j(p_j(x)-B b_j(h(x)))^2 .
\]
Integrating and substituting in \eqref{eq:F} yields
\begin{equation}\label{eq:energy}
 (M-C)\EE_{I,v}(h,p)
 \ \le\ F_{I,v}(h,p)+256\int_I |h(x)|\,dx
 \ \le\ (M+C)\EE_{I,v}(h,p).
\end{equation}
Setting \(h=0\) gives \(F_{I,v}(0,p)\ge0\), with equality for \(p_j=B b_j(0)\). Thus \(P_{I,v}(0)=0\). The term \(256\int_I|h|\) is independent of \(v\), which will allow us to compare grids.

We will use a bound for each level separately. For fixed \(h,j,x\), let \(\phi\) be the summand in \eqref{eq:F}, so that
\begin{equation}\label{eq:point}
 \phi(y)=M\big(y-Bb_j(h(x))\big)^2-A_{j,x}(y).
\end{equation}
For \(u=B b_j(h(x))\), \eqref{eq:endbound} gives
\begin{equation}\label{eq:minpoint}
 \phi(y)-\phi(u)
 =M(y-u)^2-\big(A_{j,x}(y)-A_{j,x}(u)\big)
 \ge(M-C)(y-u)^2.
\end{equation}

\begin{lemma}\label{lem:attain}
For every fixed \(v\), the minimum in \eqref{eq:P} is attained. If \(N\) is an integer with \(N\ge\|h\|_\infty\), there is a minimizer with \(p_j=Bb_j(0)\) for \(j\notin(-N,N]\) and with every \(p_j\) constant on each open subinterval of an elementary interval where \(h,\lambda,\rho\) are constant.
\end{lemma}
\begin{proof}
Set \(p_j=0\) for \(j>N\) and \(p_j=B\) for \(j\le-N\). This preserves both monotonicities and the endpoint constraints. At each affected entry we have set \(p_j(x)=B b_j(h(x))\), which minimizes \eqref{eq:point} by \eqref{eq:minpoint}.

Subdivide each elementary interval in \(I\) at the jumps of \(h,\lambda,\rho\). The partition is finite, since \(h\) has finitely many jumps and each distance index is monotone with values in \(\{0,\ldots,H\}\) on an elementary interval. Within each open interval of the partition, the integrand depends on \(x\) only through the finite vector \((p_j(x))_{-N<j\le N}\). Among the vectors that occur there in a given feasible array, choose one minimizing the integrand and use it throughout that interval. This cannot increase the integral.

The resulting vectors are still coordinatewise nonincreasing from one interval to the next, since each is a vector from the original array on its own interval. Fill in the interior partition points by left limits. The array remains feasible, and there are only finitely many arrays of this form. A minimum among them is therefore a minimum in \eqref{eq:P}.
\end{proof}

\begin{lemma}\label{lem:compute}
With rational coordinates and explicitly listed servers, the comparison in \eqref{eq:rule} at \(v(I)\) takes polynomial time.
\end{lemma}
\begin{proof}
Apply \lem{lem:attain} to \(h^{\rm L}\) and \(h^{\rm R}\) separately. For both counts we can use \(N=1+\max_{x\in I}|h(x)|\), where \(h\) is the count before the assignment. We describe how to compute either minimum.

Fix an open interval of the partition in \lem{lem:attain} and a level \(-N<j\le N\). The function \(\phi\) in \eqref{eq:point} is the same at every \(x\) in this interval, with the corresponding new count substituted for \(h\). For a constant entry \(p_j\) on the interval,
\[
 \phi(p_j)=\phi(0)+\sum_{y=1}^B\big(\phi(y)-\phi(y-1)\big)\ind\{p_j\ge y\}.
\]
Multiply this identity by the interval length to obtain the contribution to \eqref{eq:F}. Use one binary variable for each indicator. A one at \(y\) forces a one at \(y-1\) if \(y>1\), a one on the preceding interval at the same \(j,y\), and a one at level \(j-1\) on the same interval at the same \(y\), whenever the corresponding variables exist. These implications encode the threshold representation and both monotonicities. The endpoint constraints in \(\CC_{I,v}\) fix some variables to zero or one.

Form a directed graph with a vertex for each variable and two additional vertices, the source and sink. A cut assigns value one to the variables on the source side. For each implication \(X\Rightarrow Y\), add an arc from \(X\) to \(Y\) of capacity one plus the sum of the absolute values of all linear coefficients. Use this same capacity for an arc from the source to each variable fixed to one and from each variable fixed to zero to the sink.

For a variable \(X\) with coefficient \(c>0\), add an arc from \(X\) to the sink of capacity \(c\), contributing \(cX\). For \(c<0\), add an arc from the source to \(X\) of capacity \(-c\), contributing \((-c)(1-X)=cX-c\). A feasible array gives a cut of capacity at most the sum of the absolute coefficients. Thus a minimum cut satisfies every constraint, and among such cuts the capacity equals the objective up to an additive constant.

For each of \(h^{\rm L}\) and \(h^{\rm R}\), recover the minimizing entries \(p_j\) by counting the indicators on the source side for each interval and level. Evaluate \eqref{eq:F} on that array to obtain the corresponding minimum in \eqref{eq:rule}. This accounts for the additive constants, which can differ between the two cuts.

For the running time, take \(v=v(I)\). By \eqref{eq:Ebound}, \(E(I)\le3+\log(m-1)\). For \(v>0\), minimality in \eqref{eq:index} gives \(H_v=64H_{v-1}<64(2\cdot10^6+8192E(I))\), and \(H_0\) is constant. Thus \(H=O(1+\log m)\) and \(B=O(H^{1/3})\) by \eqref{eq:scales}.

Within each elementary interval, \(e(x)\) is constant. For an available endpoint, the index \(\lambda\) or \(\rho\) can change only at distances \(2^{e(x)+s}\) from that endpoint for \(s=0,\ldots,H-1\). An unavailable endpoint gives a constant index. The two counts in \eqref{eq:counts} change only at request positions and sites, so there are \(O(m(H+1)+n)\) intervals in either partition. Each interval needs at most \(2NB\) variables, with \(N\le n+1\), and each variable has a bounded number of incident arcs.

All these breakpoints can be computed exactly. In \eqref{eq:localE} and \eqref{eq:unit}, floors and ceilings of logarithms are determined by comparing positive rationals with powers of two. The magnitude of each exponent is polynomial in the input bit length and \(B+H\). The formulas in \sect{sec:arrays} and the arc capacities use sums of polynomially many rational terms of polynomial bit length. Clearing denominators therefore gives integer capacities of polynomial bit length, and a polynomial-time minimum cut algorithm suffices.
\end{proof}

\section{Paying for an assignment at a fixed index}\label{sec:pay}

Fix a gap \(I=(0,L)\), an index \(v\), and a request at \(a\in[0,L]\) with no available server at \(a\). We assume at least one endpoint is available and keep availability fixed while evaluating the assignment. Write \(P,F,\CC\) for \(P_{I,v},F_{I,v},\CC_{I,v}\).

Use \(b=L-a\), \(\IL=(0,a)\), \(\IR=(a,L)\), and the counts in \eqref{eq:counts} for each available side. This also covers a request at an unavailable endpoint. For \(a=0\), the rightward assignment crosses all of \(I\), and for \(a=L\), the leftward assignment does so.

When both endpoints are available, we will give sufficient conditions for
\begin{equation}\label{eq:pay}
 \max\{P(h^{\rm L})-a,P(h^{\rm R})-b\}\ \ge\ P(h).
\end{equation}
For \(v=v(I)\), \eqref{eq:rule} chooses a side attaining the maximum in \eqref{eq:pay}. We prove the sufficient conditions at this index in \sect{sec:arrays} and handle changes in availability in \sect{sec:merge}.

\subsection{Shifting the level indices}

For each available side, take an array attaining the corresponding minimum, which exists by \lem{lem:attain}. Denote it by \(u^{\rm L}\) for \(P(h^{\rm L})\) and \(u^{\rm R}\) for \(P(h^{\rm R})\). Shift its level index on the interval crossed by the assignment using the applicable row below.
\[
\begin{array}{c|cc}
 &x\in\IL &x\in\IR\\ \hline
 p_j(x)&u^{\rm L}_{j-1}(x)&u^{\rm L}_{j}(x)\\
 q_j(x)&u^{\rm R}_{j}(x)&u^{\rm R}_{j+1}(x).
\end{array}
\]
If \(a\in I\), fill in the entries at \(a\) by their left limits. The shifts preserve monotonicity in \(j\), monotonicity in \(x\) on each side of \(a\), and the prescribed values for sufficiently large \(|j|\). For either shifted array \(u\) we also have
\begin{equation}\label{eq:jump}
 u_j(x)\ge u_{j-1}(x')\qquad(x\in\IL,\ x'\in\IR,\ j\in\ZZ).
\end{equation}
Indeed, for \(p\), \eqref{eq:jump} compares \(u^{\rm L}_{j-1}\) at the two points. For \(q\), it compares \(u^{\rm R}_j\). Since \(u_{j-1}(x')\ge u_j(x')\), this proves monotonicity across \(a\). If both endpoints are available, it follows that \(p,q\in\CC\). We check the extra constraint for a single available endpoint in \lem{lem:forced}.

Reindexing preserves the squared errors because \(b_{j-1}(h-1)=b_j(h)=b_{j+1}(h+1)\). On \(\IL\), the correction at level \(j-1\) in \(F(h^{\rm L},u^{\rm L})\) is compared with that at level \(j\) in \(F(h,p)\). Only \(j=1\) switches arrays. At \(y=p_1(x)\) the difference of the integrands is \(-V_{\rho(x)}(y)+U_{\lambda(x)}(y)=d_x(y)\). On \(\IR\), the shift from \(j\) to \(j+1\) switches arrays only at \(j=0\), giving \(-d_x(q_0(x))\). Thus for each available side we have
\begin{align}
 P(h^{\rm L})&=F(h,p)+\int_{\IL}d_x(p_1(x))\,dx,\label{eq:shiftL}\\
 P(h^{\rm R})&=F(h,q)-\int_{\IR}d_x(q_0(x))\,dx.\label{eq:shiftR}
\end{align}

\begin{lemma}\label{lem:forced}
If only the left endpoint is available, \(P(h^{\rm L})\ge P(h)+256a\). If only the right endpoint is available, \(P(h^{\rm R})\ge P(h)+256b\). These bounds hold for every \(v\).
\end{lemma}
\begin{proof}
When only the left endpoint is available, \(u^{\rm L}_j=B\) for \(j\le0\). The shifted array \(p\) satisfies the same constraint and \(p_1=B\) on \(\IL\). Thus \(p\in\CC\), and \eqref{eq:end} gives \(d_x(p_1)=256\) on \(\IL\). By \eqref{eq:shiftL},
\[
 P(h^{\rm L})=F(h,p)+256a\ge P(h)+256a .
\]
With only the right endpoint available, \(u^{\rm R}_j=0\) for \(j\ge1\). Thus \(q\in\CC\) and \(q_0=0\) on \(\IR\). Using \(d_x(0)=-256\) in \eqref{eq:shiftR} gives \(P(h^{\rm R})=F(h,q)+256b\ge P(h)+256b\).
\end{proof}

\subsection{A sufficient condition on the corrections}

Assume both endpoints are available. Since \(F(h,p),F(h,q)\ge P(h)\), the identities \eqref{eq:shiftL} and \eqref{eq:shiftR} show that either of the following inequalities suffices for \eqref{eq:pay}.
\[
 \int_{\IL}d_x(p_1(x))\,dx\ge a,\qquad
 \int_{\IR}d_x(q_0(x))\,dx\le-b .
\]
Fix an integer \(r\in[0,B]\). We allow a loss of \(500\) in the first integrand where \(p_1(x)<r\), and in the second where \(q_0(x)>r\). The key is that the same \(r\) occurs on both sides. If both inequalities on the entries occur, \eqref{eq:jump} forces a difference of at least two between \(p\) and \(q\) at the affected entries. We use the resulting decrease in the sum of the two objectives to cover the losses.

Let \(\ell\) on \(\IL\) and \(u\) on \(\IR\) be integrable functions satisfying
\begin{equation}\label{eq:av}
    \int_{\IL}\ell(x)\,dx\ge a,\qquad \int_{\IR}u(x)\,dx\le-b .
\end{equation}
For every \(y\in\{0,\ldots,B\}\) and almost every \(x\) on the indicated side, we also require
\begin{align}
 d_x(y)&\ge \ell(x)-500\cdot\ind\{y<r\} &&(x\in\IL),\label{eq:thrL}\\
 d_x(y)&\le u(x)+500\cdot\ind\{y>r\} &&(x\in\IR).\label{eq:thrR}
\end{align}

\begin{lemma}\label{lem:compare}
If \(r,\ell,u\) satisfy \eqref{eq:av}--\eqref{eq:thrR}, then \eqref{eq:pay} holds.
\end{lemma}

\begin{proof}
Let \(E_{\rm L}=\{x\in\IL:p_1(x)<r\}\) and \(E_{\rm R}=\{x\in\IR:q_0(x)>r\}\). Substituting \(y=p_1(x)\) in \eqref{eq:thrL} and \(y=q_0(x)\) in \eqref{eq:thrR}, and using \eqref{eq:av} in \eqref{eq:shiftL}--\eqref{eq:shiftR}, gives
\begin{align}
 P(h^{\rm L})-a&\ge F(h,p)+\int_{\IL}\ell-a-500|E_{\rm L}|\notag\\
               &\ge F(h,p)-500|E_{\rm L}|,\label{eq:lossL}\\
 P(h^{\rm R})-b&\ge F(h,q)-\int_{\IR}u-b-500|E_{\rm R}|\notag\\
               &\ge F(h,q)-500|E_{\rm R}|.\label{eq:lossR}
\end{align}
If either set has length zero, \eqref{eq:pay} follows from \(F(h,p),F(h,q)\ge P(h)\).

Suppose both sets have positive length. Since \(q_0\ge r+1\) somewhere in \(\IR\), \eqref{eq:jump} gives \(q_1\ge r+1\) everywhere in \(\IL\). Likewise \(p_1\le r-1\) somewhere in \(\IL\) gives \(p_0\le r-1\) throughout \(\IR\). Consequently
\[
       q_1-p_1\ge2\ \text{on }E_{\rm L},\qquad
       q_0-p_0\ge2\ \text{on }E_{\rm R}.
\]
For fixed \(j,x\), take \(\phi\) from \eqref{eq:point}. Its quadratic term has second difference \(2M\), so \eqref{eq:curv} gives
\[
 \phi(y+1)-2\phi(y)+\phi(y-1)\ge 2M-C\qquad (1\le y<B).
\]
We now reduce the difference between the entries of \(p\) and \(q\) wherever \(q_j(x)\ge p_j(x)+2\). Define entrywise
\[
             p'=\min\{p+1,q\},\qquad q'=\max\{q-1,p\}.
\]
Taking pointwise minima and maxima preserves both monotonicities. At each entry the two new values lie between the old values, so they satisfy the grid bounds and preserve any common fixed value. Hence \(p',q'\in\CC\). Put \(s=p_j(x)\) and \(t=q_j(x)\). If \(t\le s+1\), then \((p'_j(x),q'_j(x))=(t,s)\), which preserves \(\phi(s)+\phi(t)\). If \(t\ge s+2\), the new pair is \((s+1,t-1)\), and
\begin{align*}
 \phi(s)+\phi(t)-\phi(s+1)-\phi(t-1)
 &=\sum_{y=s+1}^{t-1}\big(\phi(y+1)-2\phi(y)+\phi(y-1)\big)\\
 &\ge(t-s-1)(2M-C)\ge2M-C .
\end{align*}
Thus the sum of the two contributions at each \((j,x)\) never increases. It decreases by at least \(2M-C\) at level \(1\) on \(E_{\rm L}\) and level \(0\) on \(E_{\rm R}\). Summing and integrating gives
\begin{align*}
 F(h,p)+F(h,q)
 &\ge F(h,p')+F(h,q')+(2M-C)(|E_{\rm L}|+|E_{\rm R}|)\\
 &\ge 2P(h)+(2M-C)(|E_{\rm L}|+|E_{\rm R}|).
\end{align*}
Adding \eqref{eq:lossL} and \eqref{eq:lossR} now gives
\begin{align*}
 (P(h^{\rm L})-a)+(P(h^{\rm R})-b)
 &\ge 2P(h)+(2M-C-500)(|E_{\rm L}|+|E_{\rm R}|)\\
 &\ge 2P(h).
\end{align*}
At least one of the two terms is therefore at least \(P(h)\).
\end{proof}

\section{Constructing the corrections}\label{sec:arrays}

\subsection{A periodic sequence of thresholds}

Fix \(v\) and use \(K,B,H\) as in \sect{sec:potential}. We first choose where \(U_i(y)-V_i(y)\) changes sign. Denote this grid point by \(z_i\). When \(y\) is close to \(z_i\), the difference alone is small, so we arrange for both \(U_i(y)-U_{i+1}(y)\) and \(V_i(y)-V_{i+1}(y)\) to be large. When \(y\) is far from \(z_i\), we use the sign and magnitude of \(U_i(y)-V_i(y)\) directly. We move \(z_i\) by one grid step per scale.

For every integer \(i\), let \(t_i\in\{0,\ldots,B-1\}\) be its residue modulo \(B\). Set
\begin{equation}\label{eq:wave}
 z_i=K+\min\{t_i,B-t_i\},\qquad
 f_i(y)=2\clamp_{[-128,128]}(y-z_i).
\end{equation}
The sequence \(z_i\) moves between \(K\) and \(3K\) with period \(B=4K\). We want \(U_i-V_i=f_i\) for \(0\le i\le H\). To specify the common part of the two arrays, let
\begin{equation}\label{eq:smooth}
 c_i(y)=\ind\{|y-z_i|\le130\},\qquad
 \bar c(y)=\frac1B\sum_{s=0}^{B-1}c_s(y),\qquad
 \beta(y)=\frac{1024}{K}\left(\frac{y(4K-y)}{4K^2}\right)^2 .
\end{equation}
For \(0\le i\le H\) put
\begin{align}
 W_i(y)&=64\sum_{s=i}^{H-1}\big(c_s(y)+\beta(y)-\bar c(y)\big),\label{eq:W}\\
 U_i(y)&=W_i(y)+128+f_i(y)/2,\qquad
 V_i(y)=W_i(y)+128-f_i(y)/2 .\label{eq:arrays}
\end{align}
An empty sum is zero. Over a full period the terms \(c_s(y)-\bar c(y)\) sum to zero, so each full period contributes exactly \(64B\beta(y)\) to \(W_i(y)\). We can bound the second differences of this contribution using \(\beta''\). Only the remaining partial period requires a separate estimate.

For \(0\le i\le H\) and each integer \(0\le y\le B\), put
\[
 R_i(y)=\sum_{s=i}^{H-1}\big(c_s(y)-\bar c(y)\big).
\]
There are \(261\) integers within \(130\) of \(y\), and \(z_s\) visits each at most twice per period. Thus \(B\bar c(y)\le522\). After discarding full periods in \(R_i(y)\), both the sum of \(c_s(y)\) and the sum of \(\bar c(y)\) lie in \([0,522]\). By \eqref{eq:W},
\begin{equation}\label{eq:remainder}
 W_i(y)=64\big((H-i)\beta(y)+R_i(y)\big),\qquad |R_i(y)|\le522 .
\end{equation}

We will use the following bound both for the increments of the arrays and in \sect{sec:threshold}. On \([K/2,7K/2]\), the minimum of \(y(4K-y)\) is \(7K^2/4\). Hence
\begin{equation}\label{eq:beta}
 \beta(y)\ge\frac{1024}{K}\left(\frac7{16}\right)^2
 =\frac{196}{K}>\frac{522}{4K}
 \qquad (K/2\le y\le7K/2).
\end{equation}

\begin{lemma}\label{lem:array}
The arrays are nonnegative and satisfy \eqref{eq:end}--\eqref{eq:curv}. For \(A=U,V\) and \(0\le s<H\),
\begin{equation}\label{eq:rates}
 0\le A_s(y)-A_{s+1}(y)\le66,\qquad
 |y-z_s|\le130\ \Longrightarrow\ A_s(y)-A_{s+1}(y)\ge63 .
\end{equation}
\end{lemma}
\begin{proof}
If \(\bar c(y)>0\), then \(K-130\le y\le3K+130\). Thus \(K/2\le y\le7K/2\), and \eqref{eq:beta} gives \(\beta(y)>522/B\ge\bar c(y)\). When \(\bar c(y)=0\), we have \(\beta(y)\ge0\). Since \(0\le y(4K-y)\le4K^2\) on \([0,B]\), in either case \(0\le\beta(y)-\bar c(y)\le1024/K\). By \eqref{eq:W},
\[
 W_s(y)-W_{s+1}(y)=64\big(c_s(y)+\beta(y)-\bar c(y)\big).
\]
If \(c_s(y)=0\), then \(|y-z_s|>130\) and \(|z_{s+1}-z_s|=1\), so \(f_s(y)=f_{s+1}(y)\) by \eqref{eq:wave}. Both increments in \eqref{eq:rates} then lie in \([0,64\cdot1024/K]\). If \(c_s(y)=1\), the change in \(f_s(y)/2\) has absolute value at most one, so for \(A=U,V\)
\[
 63\le A_s(y)-A_{s+1}(y)\le64(1+1024/K)+1\le66.
\]
Finally \(W_i\ge0\) and \(|f_i|\le256\) give nonnegativity. Equation \eqref{eq:end} follows from \(W_i(0)=W_i(B)=0\), \(f_i(0)=-256\) and \(f_i(B)=256\).

For \(u=0,B\), \eqref{eq:smooth} gives \(\beta(y)\le1024(y-u)^2/K^3\). If \(y\ne u\), then \eqref{eq:remainder} gives
\begin{align*}
 |A_i(y)-A_i(u)|
 &\le W_i(y)+256\\
 &\le64\big(H\cdot1024(y-u)^2/K^3+522\big)+256\\
 &\le\big(64(1024+522)+256\big)(y-u)^2\le C(y-u)^2 .
\end{align*}
Here \(H\le K^3\) and \((y-u)^2\ge1\). For \(y=u\) both sides of \eqref{eq:endbound} vanish.

For \(0\le y\le B\), differentiating \eqref{eq:smooth} gives
\[
 \beta''(y)=\frac{1024}{K^3}\left(2-\frac{3y}{K}+\frac{3y^2}{4K^2}\right),
 \qquad |\beta''(y)|\le\frac{3072}{K^3}.
\]
For \(1\le y<B\) this implies
\[
 \left|\beta(y+1)-2\beta(y)+\beta(y-1)\right|
 =\left|\int_0^1\int_{y-1+t}^{y+t}\beta''(s)\,ds\,dt\right|
 \le\frac{3072}{K^3}.
\]
The second differences of \(R_i\) and \(f_i/2\) have absolute values at most \(4\cdot522\) and \(4\cdot128\), respectively. Substituting \eqref{eq:remainder} into \eqref{eq:arrays} therefore yields
\begin{align*}
 |A_i(y+1)-2A_i(y)+A_i(y-1)|
 &\le 64\big(H\cdot3072/K^3+4\cdot522\big)+4\cdot128\\
 &\le 64(3072+4\cdot522)+512<C .
\end{align*}
\end{proof}

\subsection{Different distance units within one gap}\label{sec:tail}

As in Peng and Wu~\cite{PW}, we count distance scales relative to the length of each elementary interval. The distance indices can therefore vary with the elementary interval even at the same distance. We show why rounding \(e(x)\) as in \eqref{eq:unit} lets us use a single \(r\) in \lem{lem:compare}.

Here and in \sect{sec:threshold} let \(I=(0,L)\) have two available endpoints, let the request be at \(0<a<L\), and use \(b,\IL,\IR\) as in \sect{sec:rule}. Fix \(v\) with \(H_v\ge 2\cdot10^6+8192E(I)\). Define
\begin{align*}
 J_0&=\lceil\log L\rceil,\qquad i(x)=J_0-e(x),\\
 \dL(x)&=J_0-\lceil\log x\rceil,\qquad
 \dR(x)=J_0-\lceil\log(L-x)\rceil .
\end{align*}
By \eqref{eq:unit}, \(2^{e(x)}=\delta_x\le w(x)/16\le L/16\), so \(i(x)\ge4\). We have
\[
 \lambda(x)=\clamp_{[0,H]}(i(x)-\dL(x)),\qquad
 \rho(x)=\clamp_{[0,H]}(i(x)-\dR(x)).
\]
Since \(e(x)\) is a multiple of \(B\) and \(z_i\) has period \(B\),
\begin{equation}\label{eq:phase}
                  z_{i(x)}=z_{J_0} \quad\text{throughout }I,
\end{equation}
even when \(i(x)>H\). If \(i(x)\le H\), we can compare both arrays with their values at \(i(x)\). If \(i(x)>H\), the last index available is \(H\), and \(z_H\) may differ from \(z_{J_0}\). In that case \lem{lem:threshold} uses a full period of increments ending at \(H\). This requires \(\lambda(x)\le H-B\) on the left or \(\rho(x)\le H-B\) on the right. The next lemma bounds the lengths where these conditions fail.

\begin{lemma}\label{lem:tail}
Let \(X_{\rm L}=\{x\in\IL:\lambda(x)>H-B\}\) and
\(X_{\rm R}=\{x\in\IR:\rho(x)>H-B\}\). Then
\[
       |X_{\rm L}|\le a/2048,\qquad |X_{\rm R}|\le b/2048 .
\]
\end{lemma}
\begin{proof}
For \(x\in X_{\rm L}\), the definition of \(\lambda(x)\) gives \(\lceil\log x\rceil-e(x)>H-B\), so \(a>x>2^{H-B}\delta_x\). By \eqref{eq:slack} and the assumption on \(H\), we have \(H-2B-4\ge H/2\ge4096E(I)\). Hence \eqref{eq:unit} gives
\[
 w(x)<2^{B+4}\delta_x<a\,2^{-(H-2B-4)}\le a\,2^{-4096E(I)}.
\]
Let \(d\) be the rightmost initial site in \([0,a]\) in the translated coordinates. If \(d>0\), the interval \([0,d]\) is a union of whole elementary intervals up to endpoints. By \eqref{eq:entropy},
\[
 \int_0^d\log\frac{a}{w(x)}\,dx
  =d\,\eta([0,d])+d\log(a/d)
  \le d(E(I)-1)+a\le aE(I),
\]
where we used \eqref{eq:Ebound} and \((d/a)\log(a/d)\le1\). On \(X_{\rm L}\cap(0,d)\) we have \(\log(a/w(x))\ge4096E(I)\), and on the rest of \((0,d)\) the integrand is nonnegative. Thus
\[
 4096E(I)|X_{\rm L}\cap(0,d)|\le\int_0^d\log\frac{a}{w(x)}\,dx\le aE(I).
\]
It follows that \(|X_{\rm L}\cap(0,d)|\le a/4096\), which holds also for \(d=0\). If \((d,a)\) meets \(X_{\rm L}\), take \(x\) in the intersection. Since there is no site strictly between \(d\) and \(a\), we have \(a-d\le w(x)<a2^{-4096E(I)}\). Hence
\[
 |X_{\rm L}|\le a/4096+a2^{-4096E(I)}\le a/2048.
\]
Reflect the sites and the request by \(x\mapsto L-x\). This reverses the elementary lengths and preserves \(E(I)\). Except at the finitely many sites, the reflected unit at \(L-x\) equals \(\delta_x\), so the reflected left distance index there is \(\rho(x)\). Applying the left bound with the request now at \(b\) gives \(|X_{\rm R}|\le b/2048\).
\end{proof}

\subsection{Verification of the threshold inequalities}\label{sec:threshold}

For the proof of \eqref{eq:av}, we introduce a common shift \(\gamma\) in the two integrands. A positive shift helps the lower bound on the left integral. A negative shift helps the upper bound on the right integral. Set
\[
 \gamma=\begin{cases}-24 & a\le L/2,\\24 & a>L/2,\end{cases}
 \qquad r=z_{J_0}+\gamma/2.
\]
Since \(K\le z_{J_0}\le3K\), we have \(K-12\le r\le3K+12\), so \(r\) is a grid point. For each \(x\), put \(\iota=\min\{i(x),H\}\). We suppress the argument \(x\) in \(\lambda,\rho,\dL,\dR\). Adding and subtracting \(U_\iota(y)\) and \(V_\iota(y)\) and using \eqref{eq:arrays} gives
\begin{equation}\label{eq:split}
 d_x(y)=f_{\iota}(y)+\big(U_\lambda(y)-U_{\iota}(y)\big)
                 -\big(V_\rho(y)-V_{\iota}(y)\big).
\end{equation}
Clipping to \([0,H]\) is nondecreasing and \(1\)-Lipschitz. Thus \(0\le\iota-\lambda\le\dL\) and \(0\le\iota-\rho\le\dR\). Summing \eqref{eq:rates} from \(\lambda\) to \(\iota-1\) for \(U\) and from \(\rho\) to \(\iota-1\) for \(V\) gives
\begin{equation}\label{eq:diff}
 0\le U_\lambda(y)-U_\iota(y)\le66\dL,\qquad
 0\le V_\rho(y)-V_\iota(y)\le66\dR.
\end{equation}
Define the functions
\[
 \ell_0(x)=\gamma+63\min(\dL,3)-66\dR,\qquad
 u_0(x)=\gamma+66\dL-63\min(\dR,3).
\]

\begin{lemma}\label{lem:threshold}
For almost every \(x\in\IL\setminus X_{\rm L}\) and all grid points \(y\ge r\) we have \(d_x(y)\ge\ell_0(x)\). For almost every \(x\in\IR\setminus X_{\rm R}\) and all grid points \(y\le r\) we have \(d_x(y)\le u_0(x)\). For every grid point \(y\) and almost every \(x\in I\),
\[
    \ell_0(x)-469\le d_x(y)\le u_0(x)+469.
\]
\end{lemma}
\begin{proof}
By \eqref{eq:split}, \eqref{eq:diff} and \(|f_\iota|\le256\),
\[
  -256-66\dR\le d_x(y)\le256+66\dL .
\]
Since \(|\gamma|\le24\), the two estimates imply
\[
 \ell_0(x)-d_x(y)\le24+3\cdot63+256=469,\qquad
 d_x(y)-u_0(x)\le256+24+3\cdot63=469.
\]

First suppose \(i(x)\le H\). Then \(\iota=i(x)\), \(z_\iota=z_{J_0}\) and \(f_\iota(r)=2(r-z_{J_0})=\gamma\) by \eqref{eq:phase} and \eqref{eq:wave}. If \(r\le y\le z_\iota+127\), then \(|y-z_\iota|\le127\) since \(|r-z_\iota|=12\). The sequence \(z_s\) moves by one per step, so \(|y-z_s|\le127+3=130\) for \(s=\iota-1,\iota-2,\iota-3\). Since \(\iota-\lambda=\min(\dL,\iota)\) and \(\iota\ge4\), \eqref{eq:rates} gives
\[
 U_\lambda(y)-U_\iota(y)=\sum_{s=\lambda}^{\iota-1}(U_s(y)-U_{s+1}(y))\ge63\min(\dL,3).
\]
Using \(f_\iota(y)\ge\gamma\) and \eqref{eq:diff} in \eqref{eq:split} gives \(d_x(y)\ge\gamma+63\min(\dL,3)-66\dR=\ell_0(x)\). If \(y\ge z_\iota+128\), then \(d_x(y)\ge256-66\dR\ge\ell_0(x)\).

For \(z_\iota-127\le y\le r\), the last \(\min(\dR,3)\) increments in \(V_\rho(y)-V_\iota(y)\) are at least \(63\) each, and \(f_\iota(y)\le\gamma\). Thus \(d_x(y)\le\gamma+66\dL-63\min(\dR,3)=u_0(x)\). For \(y\le z_\iota-128\) we have \(d_x(y)\le-256+66\dL\le u_0(x)\).

Now suppose \(i(x)>H\). Then \(\iota=H\). On \(\IL\setminus X_{\rm L}\) we have
\(x\le 2^{H-B}\delta_x\) by \(\lambda\le H-B\), and \(L>2^H\delta_x\) by \(J_0-e(x)>H\). Thus \(L-x>(2^H-2^{H-B})\delta_x\ge 2^{H-1}\delta_x\) and \(\rho=H\).
For \(r\le y\le7K/2\), we have \(y\ge K-12\ge K/2\), so \(\beta(y)\ge196/K\) by \eqref{eq:beta}. By periodicity, \(f_{H-B}=f_H\) and \(\sum_{s=H-B}^{H-1}(c_s(y)-\bar c(y))=0\). Since \(\lambda\le H-B\), monotonicity in \eqref{eq:rates} and the formulas \eqref{eq:W}--\eqref{eq:arrays} give
\[
 U_\lambda(y)-U_H(y)\ge U_{H-B}(y)-U_H(y)
     =64B\beta(y)\ge64\cdot4K\cdot196/K>469 .
\]
Consequently \(d_x(y)>-256+469=213\ge\ell_0(x)\). If \(y>7K/2\), then \(d_x(y)\ge f_H(y)=256\ge\ell_0(x)\).

On \(\IR\setminus X_{\rm R}\), we have \(L-x\le2^{H-B}\delta_x\) and \(x>2^{H-1}\delta_x\). Thus \(\lambda=H\) and \(\rho\le H-B\). For \(K/2\le y\le r\le3K+12\), the same sum over a period gives
\[
 V_\rho(y)-V_H(y)\ge V_{H-B}(y)-V_H(y)=64B\beta(y)>469.
\]
Hence \(d_x(y)<256-469=-213\le u_0(x)\). For \(y<K/2\), \(d_x(y)\le f_H(y)=-256\le u_0(x)\).
\end{proof}

\begin{proposition}\label{prop:local}
Suppose both endpoints of \(I\) are available and \(H_v\ge 2\cdot10^6+8192E(I)\). Then \(P_{I,v}\) satisfies \eqref{eq:pay} with availability held fixed. In particular, the choice in \eqref{eq:rule} increases \(P_{I,v(I)}\) by at least its cost.
\end{proposition}
\begin{proof}
Take \(\ell=\ell_0-500\cdot\ind_{X_{\rm L}}\) and \(u=u_0+500\cdot\ind_{X_{\rm R}}\). In \eqref{eq:thrL}, if \(x\in X_{\rm L}\) or \(y<r\), the right side is at most \(\ell_0(x)-500\), so the bound with \(469\) in \lem{lem:threshold} suffices. Otherwise the lemma gives \(d_x(y)\ge\ell_0(x)\). For \eqref{eq:thrR}, if \(x\in X_{\rm R}\) or \(y>r\), then \(d_x(y)\le u_0(x)+469\le u_0(x)+500\). Otherwise \(d_x(y)\le u_0(x)\). It remains to prove \eqref{eq:av}.

Put \(\xi=2^{J_0-1}/L\in[1/2,1)\). For integers \(s\ge1\), the fraction of \(I\) where \(\dL\ge s\) is \(\xi 2^{1-s}\), since this is the condition \(x\le2^{J_0-s}\). The distribution of \(\dR\) is the same. For any nonnegative integer \(d\), \(d=\sum_{s\ge1}\ind\{d\ge s\}\). Integrating these indicators, with the sum stopped at \(3\) for the truncated term, gives
\begin{align*}
 \frac1L\int_I\min(\dL,3)&=\sum_{s=1}^3 \xi 2^{1-s}=7\xi/4,\\
 \frac1L\int_I \dR&=\sum_{s\ge1}\xi 2^{1-s}=2\xi,\\
 \frac1L\int_I(\ell_0-\gamma)&=63\cdot7\xi/4-66\cdot2\xi=-87\xi/4\ge-87/4.
\end{align*}
On \((0,L/2)\), the fractions where \(\dL\ge1,2,3\) are \(1,\xi,\xi/2\), respectively. Since \(L/2<L-x<L\), we have \(\dR\in\{0,1\}\), and \(\dR=1\) precisely when \(x\ge L-2^{J_0-1}\). The fraction of the left half satisfying this inequality is \((L/2-L+2^{J_0-1})/(L/2)=2\xi-1\). Therefore
\[
 \frac{2}{L}\int_0^{L/2}(\ell_0-\gamma)=63(1+3\xi/2)-66(2\xi-1)=129-37.5\xi\ge91.5 .
\]
As \(x\) increases, \(\dL\) is nonincreasing and \(\dR\) is nondecreasing. Hence \(\ell_0-\gamma\) is nonincreasing, so its average on \((0,a)\) is at least its average on \((0,L)\), and for \(a\le L/2\) it is at least its average on \((0,L/2)\). Since \(\dL(L-x)=\dR(x)\), the right average satisfies
\[
 \frac1b\int_{\IR}(u_0-\gamma)
   =-\frac1b\int_0^b(\ell_0-\gamma).
\]
Applying the same average bounds with \(b\) in place of \(a\), and restoring \(\gamma\), yields
\[
\begin{array}{c|cc}
 & \displaystyle\frac1a\int_{\IL}\ell_0 &\displaystyle\frac1b\int_{\IR}u_0\\[4pt]\hline
 a\le L/2 &\ge91.5-24&\le-24+87/4\\
 a>L/2 &\ge24-87/4&\le24-91.5
\end{array}
\]
The smaller of \(91.5-24\) and \(24-87/4\) is \(9/4\). Subtracting \(500|X_{\rm L}|/a\) from the first average and adding \(500|X_{\rm R}|/b\) to the second gives, by \lem{lem:tail},
\[
 \frac1a\int_{\IL}\ell\ge\frac94-\frac{500}{2048}>1,\qquad
 \frac1b\int_{\IR}u\le-\frac94+\frac{500}{2048}<-1 .
\]
This proves \eqref{eq:av}, so \lem{lem:compare} applies.
\end{proof}

\section{Changing the grid and bounding the total cost}\label{sec:merge}

When the last server at an interior site is used, two gaps merge. This can change the grid, the period of the thresholds, and the distance units. When an extreme site becomes unavailable, the adjacent gap keeps the same endpoints but one endpoint changes its availability. We first compare grids at fixed availability, then compare the potentials before and after a site becomes unavailable.

\begin{lemma}\label{lem:grid}
For a fixed gap \(I\), availability pattern, and crossing count \(h\), we have
\(P_{I,v}(h)\le P_{I,v'}(h)\) whenever \(v\le v'\).
\end{lemma}
\begin{proof}
Suppose \(v<v'\) and put \(B=B_v\), \(B'=B_{v'}\). Then \(B'\ge4B\). Given any feasible \(p'\) at the larger index, round each entry by
\[
             p=\left\lfloor (B/B')p'+1/2\right\rfloor .
\]
The rounding map is nondecreasing and sends \(0,B'\) to \(0,B\), respectively, so \(p\in\CC_{I,v}\). For each entry and either bit \(\alpha\in\{0,1\}\), the distance from \((B/B')p'\) to the nearest integer \(p\) is at most its distance to the integer \(B\alpha\). Hence, entrywise,
\[
 |p-B\alpha|\le |p-(B/B')p'|+|(B/B')p'-B\alpha|
           \le 2(B/B')|p'-B'\alpha|\le\tfrac12 |p'-B'\alpha|.
\]
Taking \(\alpha=b_j(h(x))\), squaring, summing over \(j\), and integrating over \(x\) gives \(\EE_{I,v}(h,p)\le\EE_{I,v'}(h,p')/4\). By \eqref{eq:energy},
\begin{align*}
 F_{I,v}(h,p)+256\int_I|h|
   &\le (M+C)\EE_{I,v}(h,p)\\
   &\le \tfrac14(M+C)\EE_{I,v'}(h,p')\\
   &\le (M-C)\EE_{I,v'}(h,p')\\
   &\le F_{I,v'}(h,p')+256\int_I|h|.
\end{align*}
The third inequality uses \((M+C)/4\le M-C\). Canceling \(256\int_I|h|\) and taking \(p'\) to be a minimizer gives \(P_{I,v}(h)\le F_{I,v}(h,p)\le P_{I,v'}(h)\).
\end{proof}

\begin{lemma}\label{lem:merge}
Suppose a site becomes unavailable. Let \(I\) be the resulting gap and \(I_1,\ldots,I_s\) its constituent gaps before the update, where \(s=1\) or \(2\). For fixed \(h\) and indices satisfying \(v\ge\max_\nu v_\nu\),
\[
 \sum_{\nu=1}^s P_{I_\nu,v_\nu}(h)\le P_{I,v}(h),
\]
where the left and right sides use availability before and after the change, respectively.
\end{lemma}
\begin{proof}
By \lem{lem:grid} we may first increase every \(v_\nu\) to \(v\). Now each \(x\) has the same unit \(\delta_x\) before and after the update. The distances determining \(\lambda(x)\) and \(\rho(x)\) can only increase, possibly to infinity. Hence the distance indices can only increase and \(A_{j,x}(y)\) can only decrease by \eqref{eq:rates}.

Take \(p\in\CC_{I,v}\). Its restriction to each \(I_\nu\) is feasible before the update because every previously unavailable outer endpoint stays unavailable. Using these restrictions and the minus sign of \(A_{j,x}\) in \eqref{eq:F} gives
\[
 \sum_\nu P_{I_\nu,v_\nu}(h)
 \le\sum_\nu P_{I_\nu,v}(h)
 \le\sum_\nu F_{I_\nu,v}(h,p|_{I_\nu})
 \le F_{I,v}(h,p).
\]
Minimizing the right side over \(p\in\CC_{I,v}\) proves the lemma.
\end{proof}

\subsection{Comparison with a prefix optimum}

Fix a prefix of \(t\) requests. Write \(\Pi_t\) for the sum of their projection distances onto \([s_1,s_m]\). By \eqref{eq:projection}, the projected online and optimum costs are \(\ALG_t-\Pi_t\) and \(\OPT_t-\Pi_t\), respectively. Choose an optimal matching of the projected requests. For each cut \(x\), let \(\sigma(x)\) be the number of servers at or to the left of \(x\) used online minus the number there used by this matching.

At the cut \(x\), the number of servers used online at or to the left of \(x\) cancels in \(h_t(x)+\sigma(x)\). The sum is therefore the number of projected requests there minus the number of servers there used by the optimum. Every matching to the servers selected by the optimum crosses the cut at least \(|h_t(x)+\sigma(x)|\) times. Matching to these servers in sorted order attains this bound at every cut, so
\begin{equation}\label{eq:projopt}
                    \OPT_t-\Pi_t=\int|h_t+\sigma|.
\end{equation}

Let \(I\) be a gap just after step \(t\). At an interior site, every server has been used online. Thus the jump of \(\sigma\) at that site equals the number of servers there left unused by the optimum. It follows that \(\sigma\) is nondecreasing on \(I\). If the left endpoint is unavailable, all servers at or to the left of each \(x\in I\) have been used online, so \(\sigma(x)\ge0\). If the right endpoint is unavailable, counting servers to the right gives \(\sigma(x)\le0\), since both matchings use exactly \(t\) servers.

For an arbitrary index \(v_I\) on each current gap \(I\), set
\[
                p_j(x)=B_{v_I} b_j(-\sigma(x))\quad(x\in I)
\]
This array is nonincreasing in \(x,j\) and has the prescribed values for \(|j|>t\) because \(|\sigma|\le t\). At an unavailable left endpoint, \(-\sigma\le0\) on \(I\), so \(p_j=0\) for \(j\ge1\). At an unavailable right endpoint, \(-\sigma\ge0\) on \(I\), so \(p_j=B_{v_I}\) for \(j\le0\). Thus \(p\in\CC_{I,v_I}\). Substituting this array into \eqref{eq:F}, using \(A_{j,x}\ge0\), and applying \eqref{eq:bits} with \(k=h_t(x)\) and \(k'=-\sigma(x)\), we obtain
\begin{align}
 \sum_I P_{I,v_I}(h_t)
 &\le\sum_I MB_{v_I}^2\int_I\sum_j\big(b_j(-\sigma(x))-b_j(h_t(x))\big)^2\,dx\notag\\
 &=\sum_I MB_{v_I}^2\int_I|h_t+\sigma|
 \le M\big(\max_I B_{v_I}^2\big)\int|h_t+\sigma|.\label{eq:prefixcost}
\end{align}

\begin{proof}[Proof of Theorems~\ref{thm:upper} and~\ref{thm:prefix}]
Fix \(1\le t\le n\). Let \(v_*\) be the maximum of \(0\) and the indices \(v(I)\) used by \eqref{eq:rule} through time \(t\). We will prove \(E(I)\le3+\HH_t^*\) for each gap \(I\) in which the algorithm made such a comparison. To use this bound even when a gap forms without any subsequent comparison, we cap its index at \(v_*\). Specifically, for the analysis give every gap \(I\) occurring through time \(t\) the index
\[
                     \widehat v(I)=\min\{v(I),v_*\}.
\]
Whenever the algorithm compares the two sides in \(I\), we have \(\widehat v(I)=v(I)\).

For \(0\le s\le t\), let \(\mathcal I_s\) be the gaps after \(s\) assignments. For a crossing count \(h\), define
\[
   \Phi_s(h)=\sum_{I\in\mathcal I_s}P_{I,\widehat v(I)}(h),
\]
using the availability of the endpoints after step \(s\) in every summand. Thus \(\Phi_{s-1}(h_s)\) uses the new crossing count with the old gaps and endpoint conditions. The distinction matters even if \(\mathcal I_s=\mathcal I_{s-1}\), since an extreme site may have become unavailable.

Initially \(\Phi_0(h_0)=0\) by \eqref{eq:energy}. Let \(a_s\) be the cost of the \(s\)-th projected assignment. With availability held fixed, a two-sided choice increases the potential of its gap by at least \(a_s\) by Proposition~\ref{prop:local}. The same holds for an assignment forced to one side by \lem{lem:forced}, which applies at every index. No other gap is crossed, and for a zero-cost assignment \(h_s=h_{s-1}\). It follows that
\[
 \Phi_{s-1}(h_s)\ge \Phi_{s-1}(h_{s-1})+a_s .
\]
When we update availability, \(\widehat v(I)\le\widehat v(I')\) for \(I\subseteq I'\) by \eqref{eq:index} and the definition of \(\widehat v\). Applying \lem{lem:merge} with \(h=h_s\) if a site becomes unavailable, we obtain
\begin{equation}\label{eq:update}
 \Phi_s(h_s)\ge\Phi_{s-1}(h_s)\ge\Phi_{s-1}(h_{s-1})+a_s .
\end{equation}
Summing \eqref{eq:update} for \(s=1,\ldots,t\) and applying \eqref{eq:prefixcost} with \(v_I=\widehat v(I)\) gives
\begin{align*}
 \ALG_t-\Pi_t=\sum_{s=1}^t a_s
   &\le\Phi_t(h_t)\le M\big(\max_{I\in\mathcal I_t} B_{\widehat v(I)}^2\big)
                    \int |h_t+\sigma|\\
   &\le MB_{v_*}^2(\OPT_t-\Pi_t),
\end{align*}
where the last inequality uses \(\widehat v(I)\le v_*\) and \eqref{eq:projopt}.

It remains to bound \(v_*\). If the comparison in \eqref{eq:rule} took place in \(I\) at time \(s\le t\), then \(N_t(I)\ge N_s(I)\ge c(I)+1\) by \sect{sec:entropy}. Projection does not change these counts because it moves requests only to the extreme sites. Since \(I\) is open, \((\overline I)^\circ=I\), so \(\overline I\) qualifies in \eqref{eq:prefixentropy}. Hence
\[
 E(I)\le3+\max_{J\subseteq\overline I}\eta(J)\le3+\HH_t^*
\]
by \eqref{eq:Ebound}. If \(v_*>0\), choose a comparison with \(v(I)=v_*\). The preceding index fails the test in \eqref{eq:index}, so
\[
 H_{v_*}=64H_{v_*-1}<64\big(2\cdot10^6+8192E(I)\big)
 \le64\big(2\cdot10^6+8192(3+\HH_t^*)\big).
\]
For \(v_*=0\) the cutoff is constant. By \eqref{eq:scales},
\[
 MB_{v_*}^2=M(4\cdot10^5)^2(64^{v_*})^{2/3}
           =M(4\cdot10^5)^2(H_{v_*}/2^{21})^{2/3}
           =O((1+\HH_t^*)^{2/3}).
\]
Since \(MB_{v_*}^2\ge1\) and \(\Pi_t\ge0\),
\[
 \ALG_t\le MB_{v_*}^2(\OPT_t-\Pi_t)+\Pi_t\le MB_{v_*}^2\OPT_t.
\]
Only the analysis uses \(t\) and \(v_*\), so the bound holds simultaneously for every prefix. This proves \thm{thm:prefix}. Taking \(t=n\), using \(\HH\le\log(m-1)\) for \(m\ge2\), and applying \lem{lem:compute} at most \(n\) times proves \thm{thm:upper}.
\end{proof}

\subsection{Asymmetry on a two-server instance}\label{sec:asymmetry}

Place one server at each of \(0,1\). We compare the two sides of \eqref{eq:rule} for the first request, initially at \(1/2\) and then at positions \(1/2\pm s\). Since the only elementary interval has length \(1\), \eqref{eq:localE} and \eqref{eq:index} give \(E((0,1))=1\) and \(v((0,1))=0\). Use \(B=B_0\), \(K=K_0\), and \(P=P_{(0,1),0}\). Then \(e(x)=-B\) by \eqref{eq:unit}.

Before the first request \(h=0\). At \(a=1/2\), \eqref{eq:counts} shows that \(B b_j(h^{\rm L}(x))\) is constant in \(x\) except at \(j=0\), and \(B b_j(h^{\rm R}(x))\) is constant except at \(j=1\). In both cases the nonconstant function equals zero on the left half and \(B\) on the right half. The constant functions at lower levels equal \(B\), and those at higher levels equal zero. Setting \(p_j\) equal to these constants minimizes their contributions by \eqref{eq:minpoint} and leaves the remaining level free to be any nonincreasing function into \(\{0,\ldots,B\}\).

We show that the constant \(y_*=B/2\) minimizes the contribution of the remaining level in both cases. For another feasible function \(y_*+\omega(x)\), the increase in the quadratic term is
\[
 M\left(\int_0^1 \omega^2+B\left(\int_0^{1/2}\omega-\int_{1/2}^1\omega\right)\right)
 \ge M\int_0^1\omega^2
\]
since \(\omega(x)\ge\omega(x+1/2)\) for \(0<x<1/2\). The product \(y(4K-y)\) is maximized at \(2K=y_*\), so \(\beta(y)\le\beta(y_*)\) by \eqref{eq:smooth}. For \(A=U,V\) and a grid point \(y\ne y_*\), \eqref{eq:arrays} and \eqref{eq:remainder} give
\[
 A_i(y)-A_i(y_*)\le64\big(R_i(y)-R_i(y_*)\big)+256
 \le128\cdot522+256<M(y-y_*)^2.
\]
Here \(y-y_*\) is a nonzero integer. For \(y=y_*\), both \(A_i(y)-A_i(y_*)\) and \(M(y-y_*)^2\) vanish. Substituting \(y=y_*+\omega(x)\) and integrating shows that the increase in the correction is at most \(M\int_0^1\omega^2\), so \(y_*\) minimizes the objective.

At the constant levels the squared error and the correction both vanish. At the remaining level the squared errors agree. The left assignment uses level \(0\), with correction \(V_{\rho(x)}\), and the right assignment uses level \(1\), with correction \(U_{\lambda(x)}\). Since the correction is subtracted,
\begin{align*}
 P(h^{\rm L})-P(h^{\rm R})
 &=\int_0^1 \big(U_{\lambda(x)}(y_*)-V_{\rho(x)}(y_*)\big)\,dx\\
 &=\int_0^1 f_{\lambda(x)}(y_*)\,dx
 \ge \tfrac34\cdot256-\tfrac14\cdot256=128 .
\end{align*}
The second equality uses \(\rho(x)=\lambda(1-x)\) and the change of variable \(x\mapsto1-x\) in the \(V\) integral. For the inequality, \(1/4<x<1\) gives \(\lceil\log x\rceil\in\{-1,0\}\). Since \(e(x)=-B\) and \(H_0\ge B\), we obtain \(\lambda(x)\in\{B-1,B\}\) and \(z_{\lambda(x)}\le K+1\). Thus \(f_{\lambda(x)}(2K)=256\) on this interval and \(f_{\lambda(x)}(2K)\ge-256\) elsewhere.

Moving the request from \(1/2\) to \(1/2\pm s\) changes \(b_0(h^{\rm L}(x))\) for the left assignment and \(b_1(h^{\rm R}(x))\) for the right assignment on an interval of length \(s\). The other bits do not change. For fixed \(p\), the correction is unchanged, and \(|p_j(x)^2-(p_j(x)-B)^2|\le B^2\). Thus the change in either objective has absolute value at most \(MB^2s\), uniformly over the same feasible set. Taking minima preserves this bound. Since \(|a-b|=2s\), at either position
\[
 (P(h^{\rm L})-a)-(P(h^{\rm R})-b)\ge128-2MB^2s-2s>0
 \qquad\left(0<s<\frac{64}{MB^2+1}\right).
\]
Thus \eqref{eq:rule} strictly favors the left server at both reflected positions.

\section{A lower bound for deterministic local algorithms}\label{sec:lower}

The construction of Antoniadis, Fischer, and T\"onnis~\cite[Section~2.1]{AFT} uses reflection to produce two blocks with surviving servers at opposite ends. We retain the recursive pairing of blocks. Since a reflection need not reverse the decision, we keep available servers at both ends and record the sign of the crossing counts instead.

Fix a deterministic local algorithm and place one server at each integer from \(1\) to \(n\). Let \(R\) be the least number such that \(\ALG\le R\OPT\) for all sequences of \(n\) requests at these sites. The ratio is finite because there are finitely many such sequences and every zero-cost input is matched at zero cost by Definition~\ref{def:local}. We have \(R\ge1\) for \(n\ge2\). For sufficiently large \(n\) put
\[
  k=\left\lfloor\frac{\log n}{6}\right\rfloor,\qquad
  W=2^{4k},\qquad d=k+2.
\]
If \(R\ge k\), the lower bound follows from \(k=\Theta(\log n)\). Assume henceforth that \(R<k\). Every partial history in the proof is run on the same placement of \(n\) servers.

\subsection{Blocks and local histories}

A basic block consists of \(W+2d-1\) consecutive sites. Call its first \(d\) sites the left end and its last \(d\) sites the right end. The open interval between the last site of the left end and the first site of the right end is its \emph{main interval}. It has length \(W\) and contains \(W-1\) sites. Since \(2d-1=2k+3\le W\) for \(k\ge1\), we can use \(2^k\) consecutive basic blocks. Indeed,
\[
        2^k(W+2d-1)\le 2^{k+1}W=2^{5k+1}\le2^{6k}\le n .
\]
For \(0\le i\le k\), a block of height \(i\) consists of \(r=2^i\) consecutive basic blocks. Its left end is the left end of its first basic block and its right end is the right end of its last basic block. Write \(S\) for the union of its \(r\) main intervals, so \(|S|=rW\). For positive height, the first and second halves of the block are its left and right children.

We construct a partial history inside a block by specifying the requests in order. The algorithm determines their assignments. Whenever we request all sites of a set, we make one request at each site from left to right.
\begin{enumerate}
\item At height zero request each of the \(W-1\) sites in the main interval once and stop.
\item At height \(i+1\), first execute a height-\(i\) history in the left child and then one in the right child. Request all still available sites in the two inner ends, namely the right end of the left child and the left end of the right child. Either stop or make one further request at the last site of the left child. We call this optional request the \emph{central request}.
\end{enumerate}
We prove by induction that every assignment stays within its block, that only central requests can incur positive cost, and that after a height-\(i\) history all available sites of the block lie in its two ends, with at least \(d-i\) in each. At height zero the requests are at distinct available sites, so each is matched there and all \(d\) sites at each end remain available.

Assume these properties for blocks of height \(i\). In particular, the left history uses no server of the right child. After both histories, requesting the still available sites of the two inner ends exhausts them at zero cost. Each outer end of the parent retains at least \(d-i\) available sites. Thus if the central request is issued, its two nearest available sites on opposite sides lie in the two outer ends of the parent. Its assignment crosses every main interval of the selected child and none of the other child. Each outer end loses at most one site, leaving at least \(d-(i+1)\) available sites in each. Even at height \(k\), each end retains at least \(d-k=2\) sites.

\begin{lemma}[Replaying histories]\label{lem:replay}
Let \(0\le i<k\). If two height-\(i\) histories can each be realized separately, executing their translated request sequences in the left and right children of any height-\((i+1)\) block, in that order, reproduces both histories with the translated assignments.
\end{lemma}
\begin{proof}
Induct on the requests in the two sequences in order. Each request at an available site is matched there. At a central request, the earlier assignments in the child being processed are translates of those in the separate execution. No assignment in the other child could have used a site in this child. Thus the available sites within the child are exactly the translates of those from the separate execution. By the preceding induction on height, both candidates for the central request are among these sites.

The interval between these two sites lies in the child being processed. The other child contributes no requests or assignments in that interval. The initial sites, the ordered history in the interval, and the current request therefore agree up to translation with the data in the separate execution. Since \(n\) is unchanged, Definition~\ref{def:local} gives the same choice.
\end{proof}

\subsection{Two types and two completions}\label{sec:triples}

At each cut \(x\), let \(h(x)\) be the number of rightward assignments across \(x\) minus the number of leftward assignments across \(x\) in the partial history. On each main interval \(h\) is constant, since every nonzero-cost assignment crosses the entire interval or misses it. We use histories admitting a representation
\begin{equation}\label{eq:type}
          h(x)=f(x)-z\quad (x\in S),\qquad f:S\longrightarrow\{0,1\},
          \qquad z\in\{0,1\}.
\end{equation}
We call \(z\) the \emph{type} of the representation. Thus \(z=0\) allows counts \(0,1\), and \(z=1\) allows counts \(-1,0\). Record the triple \((z,p,g)\), where
\[
 p=\frac{|\{x\in S:f(x)=1\}|}{|S|},
 \qquad g=\frac{\text{cost incurred in the block}}{|S|}.
\]
A triple is \emph{attainable} at height \(i\) if some height-\(i\) history run on its own admits a representation \eqref{eq:type} with these parameters. The history with no central requests has \(h=0\) on \(S\). Taking \(f\equiv z\) for \(z=0,1\) shows that \((0,0,0)\) and \((1,1,0)\) are attainable at every height.

For \(0\le i<k\), take attainable triples \((z_{\rm L},p_{\rm L},g_{\rm L})\) and \((z_{\rm R},p_{\rm R},g_{\rm R})\) at height \(i\). Choose a history and a representation \eqref{eq:type} realizing each triple. By \lem{lem:replay} we may execute the histories in the left and right children. Write \(f_{\rm L},f_{\rm R}\) for the functions in the chosen representations, translated to the two children. After exhausting the two inner ends at zero cost, we use one of the following operations. In each case the two children contribute equal lengths to \(S\) in the parent.
\begin{itemize}
\item If \(z_{\rm L}=z_{\rm R}=z\), omit the central request. On the two parts of \(S\) the counts are \(f_{\rm L}-z\) and \(f_{\rm R}-z\). Concatenating \(f_{\rm L}\) and \(f_{\rm R}\) gives the triple \(\big(z,(p_{\rm L}+p_{\rm R})/2,(g_{\rm L}+g_{\rm R})/2\big)\).
\item If \(z_{\rm L}=0\) and \(z_{\rm R}=1\), issue the central request. Just before the assignment, the counts on the main intervals of the two children are \((f_{\rm L},f_{\rm R}-1)\). Assigning to the left gives \((f_{\rm L}-1,f_{\rm R}-1)\), of type \(1\). Assigning to the right gives \((f_{\rm L},f_{\rm R})\), of type \(0\). In both cases the new function \(f\) is the concatenation of \(f_{\rm L}\) and \(f_{\rm R}\). Thus
\begin{equation}\label{eq:mixed}
              p=(p_{\rm L}+p_{\rm R})/2,\qquad g\ge (g_{\rm L}+g_{\rm R})/2+1/2.
\end{equation}
Indeed, the cost incurred in each child is its normalized cost times \(|S|/2\), and the central assignment costs at least \(|S|/2\). Dividing the sum by \(|S|\) gives the stated inequality.
\end{itemize}

\begin{lemma}[Completion]\label{lem:completion}
For every attainable triple at any height at most \(k\),
\begin{equation}\label{eq:completion}
    g\le R\min\{p,1-p\}+\eps,\qquad
    \eps=\frac{2dk\,2^k}{W}\le\frac18
\end{equation}
for all sufficiently large \(k\).
\end{lemma}
\begin{proof}
Fix an attainable triple \((z,p,g)\) at height \(i\le k\). Run a history realizing this triple in a block of \(r=2^i\) basic blocks. To complete the input to \(n\) requests, add one request at every unused server on the entire line. The final signed crossing count
\[
 h_n(x)=\#\{\text{requests at or to the left of }x\}
       -\#\{\text{servers at or to the left of }x\}
\]
equals the partial count \(h(x)\), since each added request cancels an unused server at the same position.

Choose an unused site at each end of the block, which is possible since \(d-i\ge2\). Construct a second completion by changing one of the added requests. If \(z=0\), then the first completion gives \(h_n=f\) on \(S\). Move the added request from the chosen left site to the chosen right site. This decreases the number of requests to the left of every cut in \(S\) by one, giving \(h_n=f-1\) there. If \(z=1\), the first completion gives \(h_n=f-1\) on \(S\), and moving the added request from right to left gives \(h_n=f\). Both completions have \(n\) requests at server sites and have the same prefix. Since matching in sorted order attains \(\OPT=\int|h_n|\), the contributions from \(S\) to the two optimum costs are
\[
 \int_S|f|=prW,\qquad \int_S|f-1|=(1-p)rW.
\]

Choose the completion with the smaller contribution from \(S\), breaking ties arbitrarily. Outside the block \(h_n=0\), since every exterior site has one request and one server and the block has equally many requests and servers. The distance from the first to the last site in the block is \(r(W+2d-1)-1\). Thus the part outside \(S\) within this span has length at most \(2dr\). There are \(r-1\) internal nodes in the binary tree of basic blocks and at most one central request per internal node. Only these requests can contribute to the partial crossing count. Moving one added request changes any count by at most one, so \(|h_n|\le (r-1)+1=r\) on this remaining part of the block.

The partial history costs \(grW\) under either completion, since the algorithm is deterministic and online. Applying the definition of \(R\) to the chosen completion gives
\[
 grW\le\ALG\le R\OPT\le R\big(rW\min\{p,1-p\}+2dr^2\big).
\]
Dividing by \(rW\) gives
\[
 g\le R\min\{p,1-p\}+\frac{2drR}{W}
 \le R\min\{p,1-p\}+\frac{2dk\,2^k}{W}.
\]
We used \(r\le2^k\) and \(R<k\). Since \(2dk\,2^k/W=2(k+2)k\,2^{-3k}\), the last term is at most \(1/8\) for sufficiently large \(k\).
\end{proof}

\subsection{A pair of functions for each height}

At height \(i\), \(f\) is constant on each of the \(2^i\) main intervals of equal length. Hence \(p\) is a multiple of \(2^{-i}\). To compare the two types at a common \(t\in[0,1]\), we need to allow \(p\ne t\). The upper bound on \(g\) in \lem{lem:completion} changes by at most \(R|p-t|\) when \(p\) is replaced by \(t\). Subtracting this amount from \(g\) preserves the bound at \(t\). Thus for \(0\le i\le k\) and \(z\in\{0,1\}\) define
\[
 V_i^z(t)=\max\big\{g-R|p-t|:(z,p,g)\text{ is attainable at height }i\big\}.
\]
For each \(z\) the maximum is over a nonempty finite set. Omitting all central requests realizes both types, and the \(2^i-1\) internal nodes each give at most two choices. Each function \(t\mapsto g-R|p-t|\) is piecewise linear and \(R\)-Lipschitz, so \(V_i^z\) has both properties. By \eqref{eq:completion},
\[
 g-R|p-t|
 \le R\big(\min\{p,1-p\}-|p-t|\big)+\eps
 \le R\min\{t,1-t\}+\eps.
\]
The last inequality holds since \(t\mapsto\min\{t,1-t\}\) is \(1\)-Lipschitz. The triples \((0,0,0)\) and \((1,1,0)\) give \(V_i^0(t)\ge-Rt\) and \(V_i^1(t)\ge-R(1-t)\). Combining the bounds gives
\begin{equation}\label{eq:range}
 -R\le V_i^z(t)\le R\min\{t,1-t\}+\eps,\qquad
 V_i^0(0)\ge0,\qquad V_i^1(1)\ge0 .
\end{equation}
For \(0\le i<k\), \(u,v\in[0,1]\) and \(z\in\{0,1\}\), we claim
\begin{align}
 V_{i+1}^z((u+v)/2)&\ge\tfrac12(V_i^z(u)+V_i^z(v)), \label{eq:same}\\
 \max_{z\in\{0,1\}}V_{i+1}^z((u+v)/2)&\ge\tfrac12(V_i^0(u)+V_i^1(v))+\tfrac12 .
 \label{eq:cross}
\end{align}
Take a maximizing triple for each term on the right of \eqref{eq:same} or \eqref{eq:cross}. Use \lem{lem:replay} to realize the two histories together and combine them as in \sect{sec:triples}. For the resulting triple, the two children contribute equally to \(p\), so
\begin{align*}
 g-R\left|p-\frac{u+v}{2}\right|
 &=g-\frac R2\left|(p_{\rm L}-u)+(p_{\rm R}-v)\right|\\
 &\ge g-\frac R2\big(|p_{\rm L}-u|+|p_{\rm R}-v|\big).
\end{align*}
When both types equal \(z\), we omit the central request and substitute \(g=(g_{\rm L}+g_{\rm R})/2\). The parent has type \(z\), proving \eqref{eq:same}. For types \(0,1\) in this order, we issue the central request and use \(g\ge(g_{\rm L}+g_{\rm R})/2+1/2\) from \eqref{eq:mixed}. The left side of \eqref{eq:cross} takes the maximum over both possible types of the parent.

Taking \(u=v\) in \eqref{eq:same} gives \(V_{i+1}^z\ge V_i^z\). For general \(u,v\), \eqref{eq:same} compares a midpoint at height \(i+1\) with two values at height \(i\). We will use it to control how far \(V_i^z\) lies below its least concave majorant \(F_i^z\).

The graph of \(V_i^z\) is a finite union of line segments. Its convex hull has a piecewise linear upper boundary, the graph of \(F_i^z\). The endpoints of each maximal segment of this upper boundary are vertices of the hull, so \(F_i^z=V_i^z\) there. The slope of the segment is a secant slope of \(V_i^z\), hence has absolute value at most \(R\). The upper bound in \eqref{eq:range} is concave, so it bounds \(F_i^z\) as well. The lower bounds in \eqref{eq:range} follow from \(F_i^z\ge V_i^z\). Finally, \(F_{i+1}^z\) majorizes \(V_{i+1}^z\ge V_i^z\), so \(F_{i+1}^z\ge F_i^z\).

We measure the increase in the majorants and the error incurred by using them. Define
\[
 D_i=\max_z\norm{F_{i+1}^z-F_i^z}\quad(0\le i<k),\qquad
 e_i=\max_z\norm{F_i^z-V_i^z}\quad(0\le i\le k).
\]
At height zero all assignments have cost zero and \(h=0\) on \(S\), so \(f\equiv z\). The only triples are \((0,0,0)\) and \((1,1,0)\). Thus \(V_0^0(t)=-Rt\) and \(V_0^1(t)=-R(1-t)\) are affine, giving \(e_0=0\).

\begin{lemma}\label{lem:growth}
For \(0\le i<k\),
\[
       e_{i+1}\le D_i+e_i/2,\qquad D_i+e_i\ge(1-\eps)/2.
\]
Consequently \(\sum_{i=0}^{k-1}D_i\ge k(1-\eps)/6\).
\end{lemma}
\begin{proof}
Fix \(z\) and \(t\in[0,1]\). We choose \(u,v\) with \(t=(u+v)/2\), \(V_i^z(u)=F_i^z(u)\), and \(F_i^z\) affine between \(u\) and \(v\). If \(F_i^z(t)=V_i^z(t)\), take \(u=v=t\). Otherwise let \(u\) be the closer endpoint of the maximal linear segment of \(F_i^z\) containing \(t\), breaking ties arbitrarily. Then \(v=2t-u\) lies on the same segment. By \eqref{eq:same},
\[
 V_{i+1}^z(t)\ge \tfrac12(V_i^z(u)+V_i^z(v))
    \ge \tfrac12(F_i^z(u)+F_i^z(v)-e_i)=F_i^z(t)-e_i/2.
\]
In the second inequality, the term at \(u\) is exact and \(F_i^z(v)-V_i^z(v)\le e_i\). Thus
\[
 0\le F_{i+1}^z(t)-V_{i+1}^z(t)
 \le F_{i+1}^z(t)-F_i^z(t)+e_i/2\le D_i+e_i/2 .
\]
Maximizing over \(z,t\) proves the first inequality.

By \eqref{eq:range}, the continuous function \(F_{i+1}^0-F_{i+1}^1\) is at least \(-\eps\) at \(0\) and at most \(\eps\) at \(1\). Its range therefore meets \([-\eps,\eps]\). Choose \(t\) with \(|F_{i+1}^0(t)-F_{i+1}^1(t)|\le\eps\). The larger value is at most the average plus \(\eps/2\). Applying \eqref{eq:cross} with \(u=v=t\) gives
\begin{align*}
 \tfrac12(F_{i+1}^0(t)+F_{i+1}^1(t))+\eps/2
 &\ge\max_z V_{i+1}^z(t)\\
 &\ge\tfrac12(V_i^0(t)+V_i^1(t))+1/2\\
 &\ge\tfrac12(F_{i+1}^0(t)+F_{i+1}^1(t))-D_i-e_i+1/2 .
\end{align*}
The last inequality uses \(V_i^z(t)\ge F_i^z(t)-e_i\ge F_{i+1}^z(t)-D_i-e_i\) for each \(z\). Subtracting the average gives \(D_i+e_i\ge(1-\eps)/2\). Since \(e_0=0\) and \(e_k\ge0\),
\[
 \sum_{i=0}^{k-1} e_i\le\sum_{i=0}^{k-1}e_{i+1}
 \le\sum_{i=0}^{k-1}D_i+\frac12\sum_{i=0}^{k-1}e_i .
\]
Consequently \(\sum_{i=0}^{k-1}e_i\le2\sum_{i=0}^{k-1}D_i\), and
\[
 \frac{k(1-\eps)}2
 \le\sum_{i=0}^{k-1}(D_i+e_i)
 \le3\sum_{i=0}^{k-1}D_i .
\]
\end{proof}

\subsection{A bound on the increases of concave functions}

By \lem{lem:growth}, \(\sum_iD_i\) grows at least linearly with \(k\). To obtain a lower bound on \(R\), we bound \(\sum_iD_i^{3/2}\) in terms of \(R\). The points at which the increases are largest may vary with \(i\). We first treat a single sequence of functions.

\begin{lemma}\label{lem:area}
Let \(R>0\), and let \(G_0\le G_1\le\cdots\le G_k\) be concave, \(R\)-Lipschitz functions from \([0,1]\) to \([-R,R]\). Then
\[
              \sum_{i=0}^{k-1}\norm{G_{i+1}-G_i}^{3/2}\le 24 R^{3/2}.
\]
\end{lemma}
\begin{proof}
For \(-6R\le s\le6R\), define
\[
     Q_i(s)=\max_{0\le t\le1}\big(G_i(t)-Rt^2-st\big).
\]
For fixed \(s\), the sequence \(Q_i(s)\) is nondecreasing. Since \(G_k(t)\le G_0(t)+2R\) for every \(t\), we have
\[
 \sum_{i=0}^{k-1}\big(Q_{i+1}(s)-Q_i(s)\big)=Q_k(s)-Q_0(s)\le2R .
\]
Integrating over an interval of length \(12R\) gives
\begin{equation}\label{eq:area}
 \sum_{i=0}^{k-1}\int_{-6R}^{6R}(Q_{i+1}(s)-Q_i(s))\,ds\le24R^2.
\end{equation}
Fix \(i\) with \(\Delta=\norm{G_{i+1}-G_i}>0\) and choose \(t_0\) with \(G_{i+1}(t_0)-G_i(t_0)=\Delta\). The term \(-Rt^2\) in \(Q_i\) turns a supporting line of \(G_i\) at \(t_0\) into a quadratic upper bound. We use this bound to show that \(Q_{i+1}-Q_i\) is at least \(\Delta/2\) over an interval of slopes of length \(2\sqrt{R\Delta}\).

By concavity there is a supporting slope \(b\) with \(|b|\le R\) such that
\(G_i(t)\le G_i(t_0)+b(t-t_0)\) for all \(t\). For \(0<t_0<1\), concavity puts every secant slope on the left of \(t_0\) above or equal to every secant slope on the right. All are in \([-R,R]\), so we can choose \(b\) between the two sets of slopes. At \(t_0=0,1\) take \(R,-R\), respectively. Set \(s_0=b-2Rt_0\). For \(s=s_0+v\) we have
\begin{align*}
 G_i(t)-Rt^2-st
 &\le G_i(t_0)-Rt_0^2-st_0-R(t-t_0)^2-v(t-t_0)\\
 &\le G_i(t_0)-Rt_0^2-st_0+v^2/(4R).
\end{align*}
The last inequality follows by completing the square. Taking the maximum over \(t\) gives the upper bound below. Evaluating at \(t_0\) gives the lower bound.
\begin{align*}
 Q_i(s)&\le G_i(t_0)-Rt_0^2-st_0+v^2/(4R),\\
 Q_{i+1}(s)&\ge G_i(t_0)+\Delta-Rt_0^2-st_0 .
\end{align*}
Subtracting gives
\[
       Q_{i+1}(s_0+v)-Q_i(s_0+v)\ge \Delta-v^2/(4R).
\]
For \(|v|\le\sqrt{R\Delta}\), the right side is at least \(3\Delta/4\), hence at least \(\Delta/2\). This interval of slopes \(s_0+v\) lies in \([-6R,6R]\), since \(|s_0|\le3R\) and \(\Delta\le2R\). Hence
\[
 \int_{-6R}^{6R}(Q_{i+1}(s)-Q_i(s))\,ds
 \ge 2\sqrt{R\Delta}\cdot\frac{\Delta}2=\sqrt R\,\Delta^{3/2}.
\]
Summing, using \eqref{eq:area}, and dividing by \(\sqrt R\) proves the lemma.
\end{proof}

\begin{proof}[Proof of \thm{thm:lower}]
By \eqref{eq:range}, \(-R\le F_i^z(t)\le R/2+\eps\le R\), since \(R\ge1\) and \(\eps\le1/8\). For each \(z\), the functions \(F_i^z\) are concave, \(R\)-Lipschitz and pointwise nondecreasing in \(i\). Applying \lem{lem:area} separately to \(G_i=F_i^0\) and \(G_i=F_i^1\) gives
\[
 \sum_{i=0}^{k-1}D_i^{3/2}
 \le\sum_{z=0}^1\sum_{i=0}^{k-1}\norm{F_{i+1}^z-F_i^z}^{3/2}
 \le48R^{3/2}.
\]
Consequently
\[
 48R^{3/2}\ \ge\ \sum_{i=0}^{k-1}D_i^{3/2}
 \ \ge\ k\left(\frac1k\sum_{i=0}^{k-1}D_i\right)^{3/2}
 \ \ge\ k\left(\frac{1-\eps}{6}\right)^{3/2}.
\]
The second inequality is Jensen's inequality and the third follows from \lem{lem:growth}. Since \(1-\eps\ge7/8\), we conclude \(R=\Omega(k^{2/3})=\Omega((\log n)^{2/3})\).
\end{proof}

\section{Concluding remarks}

For unrestricted deterministic algorithms the gap between the lower bound
\(\Omega(\sqrt{\log n})\) of Peserico and Scquizzato~\cite{PS} and our upper bound
\(O((\log n)^{2/3})\) remains open. The proof of \eqref{eq:cross} uses \lem{lem:replay} to combine histories realizing the maxima that define \(V_i^0(u)\) and \(V_i^1(v)\). If decisions in the right child depend on the history in the left child, replaying the second request sequence may change its assignments. Even an algorithm that always chooses one of the two nearest available sites on opposite sides could use this information.

Theorem~\ref{thm:prefix} gives an upper bound of \(O((1+\HH)^{2/3})\) for each placement. The lower bound uses many translated copies of the same block. On an irregular placement, relative positions can distinguish blocks of comparable entropy. It would be interesting to characterize families of placements on which every deterministic local algorithm has competitive ratio \(\Omega((1+\HH)^{2/3})\) as \(\HH\) grows.

\section*{Methodology statement}

\noindent\textbf{Human understanding: none.}
The human contributor proposed studying the deterministic competitive ratio in light of the recent randomized bounds. OpenAI's ChatGPT and Codex were used to develop the algorithm and the lower-bound construction, derive and check the proofs, search the literature, and write the manuscript. The checks included finite computations in Python. The mathematical arguments do not depend on these computations. No human verification or formal proof checking is claimed.

\end{document}